\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,longtable,array,enumitem,listings,xcolor}
\usepackage[margin=1.15in]{geometry}
\usepackage{tikz}
\usetikzlibrary{shapes.geometric,arrows.meta,positioning,patterns,calc,decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A machine-checked proof of G\'acs's theorem on reliable memory in one dimension}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{corC}{Corollary C}
\newtheorem*{thmD}{Theorem D}
\newtheorem*{thmE}{Theorem E}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\numberwithin{table}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Pro}{\mathbf{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Gacs}{G\'acs}
\newcommand{\pp}[1]{p.~#1}
\newcommand{\lean}[1]{{\ttfamily\let\oldus\_\def\_{\oldus\allowbreak}#1}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rd}{\operatorname{read}}
\newcommand{\Tr}{\mathrm{Tr}}

\definecolor{ink}{RGB}{40,60,100}
\definecolor{warm}{RGB}{190,90,40}
\definecolor{soft}{RGB}{225,232,244}
\definecolor{softwarm}{RGB}{248,228,214}

\lstdefinelanguage{lean}{
 morekeywords={theorem,def,structure,abbrev,namespace,end,open,import,noncomputable,section,where,fun,let,in,if,then,else},
 sensitive=true, morecomment=[l]{--}, morecomment=[n]{/-}{-/}}
\setlist{itemsep=2pt,topsep=4pt}

\title[Reliable memory in one dimension]{A machine-checked proof of G\'acs's theorem\\ on reliable memory in one dimension}
\author{Andy Walters}
\address{Independent Researcher}
\date{26 December 2026}
\subjclass[2020]{Primary 60K35, 68Q80; Secondary 68V20, 82C22}
\keywords{probabilistic cellular automata, positive rates conjecture, self-organization, formal proof, Lean}

\newcommand{\numModules}{6{,}439}
\newcommand{\numLines}{665{,}500}
\newcommand{\buildreport}{On 25 December 2026 all \numModules\ files of the release were compiled in one run from their sources, with the command \texttt{lake build Paper}, in an empty directory on a Linux machine (AArch64, Neoverse~V2) with 25 threads. The 2{,}888 files of Mathlib which are needed, and the smaller libraries, were compiled from their sources in the same run, at the pinned revisions. There were no compiled files at the start, and no cache was used. The run ended without an error (``Build completed successfully'') and with no use of \texttt{sorry}. The nineteen checks passed, and every axiom list printed in the course of the run contains only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It took 1 hour 31 minutes, 7.0 hours of processor time, and at most 13.4~GB of memory for a single process. The SHA-256 checksums of all sources were compared before and after the run. They are part of the release (\texttt{SHA256SUMS}).}

\begin{document}
\begin{abstract}
We report on a machine-checked proof, in Lean~4, of two theorems of \Gacs\ on reliable memory. The first says that there is a one-dimensional probabilistic cellular automaton with nearest-neighbour interaction which remembers one bit for ever in the presence of noise, from a start in which all cells are in the same state. This refutes the positive rates conjecture, and we derive this in the form of a published formal problem. The bound for the probability of an error at time $n$ is $n^{-c}+O(\varepsilon)$, for any given $c>1$ and all noise of a sufficiently small size $\varepsilon$, including noise that depends on the past. We also treat rings of $N$ cells. For continuous time we prove his second theorem, with the bound $t^{-c}+O(\varepsilon)$: one matrix of transition rates remembers a bit under every small perturbation of the rates. A short addition makes the error small at all times: for any given $0<\beta<1$ there is a rule for which it is at most $\varepsilon^{\beta}$ at each specified site and time, for all small $\varepsilon$.

The theorems, the construction and the plan of the proof are those of \Gacs; the automaton is a modified version of his. For the growth of the first colonies from a homogeneous start we use a modified rule for the competition of colonies, under which strength is never lost, and give a new proof. In continuous time a further argument is needed to have one matrix for all noise levels. The paper explains the construction and the new arguments, and documents all differences from the original of which we are aware, with our reasons. The Lean code was written by AI agents.

\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

Can a row of unreliable cells remember one bit for ever? Each cell has a finite number of states. At each tick of a clock it looks at its own state and at those of its two neighbours, and takes a new state by a fixed rule, which may use randomness. With a small probability $\eps$ something goes wrong, in each cell and at each step anew. There is no cell which is better than the others, no central control, and the errors go on for ever.

Every single cell will sooner or later lose what it stores, and it seems that the memory of the whole row must be lost with it. In two dimensions this is not so. Toom~\cite{Toom1980} found a very simple rule under which an infinite sheet of cells keeps a bit for ever. For one dimension the \emph{positive rates conjecture} said that it is impossible: a one-dimensional rule with neighbours in which every transition has a positive probability has only one invariant measure, and forgets its start. There were good reasons for it. In equilibrium statistical mechanics a one-dimensional system with short-range interaction has no phase transition, and no simple rule was known to work. Gray proved the conjecture for some classes of rules in continuous time~\cite{Gray1982}.

The conjecture is false. After ideas of Kurdyumov~\cite{Kurdyumov1978}, and of Tsirelson~\cite{Tsirelson1978}, who used a hierarchy built from outside, \Gacs~\cite{Gacs1986} constructed a rule in which the hierarchy is part of the state of the cells. The construction was then extended in the long paper~\cite{Gacs2001}. There the rule \emph{organizes itself}: all cells may start in the same state. The work is accompanied by a reader's guide by Gray~\cite{Gray2001}, which is itself more than forty pages long. The proof is famous for its length and difficulty. In 2024 \Gacs\ published a thoroughly revised version on the arXiv, and it is this version that we refer to throughout. The theorem is used as a building block in later work, for example by Marsan, Sablik and T\"orm\"a~\cite{Marsan2025}. For another way to build self-simulating hierarchies, by the fixed-point method, see the survey~\cite{Torma2021}.

This paper reports on a proof of the first two main theorems of~\cite{Gacs2001}, Theorems~3.1 and~3.2, that has been checked by a computer. They say the same thing in discrete and in continuous time. The automaton is not literally his. The theorems say that a rule with certain properties exists, so one may prove them with any rule, and we use a modified version of \Gacs's rule, with a different contest between growing colonies and many smaller changes. The plan of his proof carried over from beginning to end, with new arguments at two places.

\begin{thmA}[short form]
For every $c>1$ there is a probabilistic nearest-neighbour rule on $\Z$ with finitely many states, and a field of its states, such that each value of the field can be remembered from a start in which all cells have the same state: at each place and time $n\ge1$ the field has a wrong value with a probability less than $n^{-c}+O(\eps)$, for each small $\eps$ and any noise of size $\eps$.
\end{thmA}

\begin{thmD}[short form]
For every $c>0$ there are nearest-neighbour rates on $\Z$ with finitely many states, and a field of the states, such that the same holds in continuous time, with the bound $t^{-c}+O(\eps)$ for all $t>0$, for each small $\eps$ and every change of the rates by less than $\eps$.
\end{thmD}

Neither bound is good at early times, where $n^{-c}$ is large. But a wrong value at an early time needs an error nearby, and this is rare. Together the two estimates give a bound for all times.

\begin{thmE}[short form]
For every $\beta$ with $0<\beta<1$ there are a rule as in Theorem~A, and rates as in Theorem~D, for which the probability of a wrong value is at most $\eps^\beta$ at each place and each time, for each small $\eps$.
\end{thmE}

The precise statements, also for finite rings (Theorem~B), are in Section~\ref{sec:results}. As a corollary we obtain the negation of the positive rates conjecture, in the exact form of a published formal problem (Corollary~C).

\subsection{The new arguments}\label{sec:newarg}

Our proof follows \Gacs's proof section by section, with the changes listed in Section~\ref{sec:changes} and Appendix~\ref{app:departures}. One step in the proof of Theorem~A is new, and it may be of interest by itself. In a row in which all cells are equal, a hierarchy can only arise if some groups of cells, called germs, grow at the expense of others. Each germ knows its size, and tosses a coin from time to time. What rule for the contest between neighbours ensures that soon, near each place, one of them reaches the full size?

The printed rule compares sizes up to a factor $\frac54$, uses the coins in case of a near tie, and gives a germ which is complete on one side an advantage on the other. The last clause lets a germ which has finished one side finish the other. It also makes progress hard to measure, since a germ may gain on one side what it loses on the other (Section~\ref{sec:obstruction}). We did not find a complete proof for this rule, and use a different comparison. Our rule compares the \emph{number of digits} of the size, and then the coins. Then the winner of a contest is always strictly stronger than the loser. One cannot predict which germ will survive, but one can \emph{follow the winner}: near a germ of a given strength there will always be one at least as strong, at a distance which is bounded by its own size. From this we get growth by a bet on boundedly many coins at each scale, with a probability of success which does not depend on the number of scales (Section~\ref{sec:growth}). The combinatorial part does not mention cellular automata, and is proved in full in Appendix~\ref{app:growth}.

The second new argument belongs to Theorem~D. In continuous time the cells have to keep their own time, with a clock that has a finite number $N$ of positions. For a fixed $N$ such a clock is sometimes wrong, with a probability that does not depend on the noise. The printed route therefore leads to a matrix for each tolerance. To get one matrix for all noise levels we follow a wrong bit back in time to its origin. A cell which is merely late does not invent a wrong bit, so the origin is always a real error, which costs a factor $\eps$; and the errors of the clocks only decide how far away it can be (Section~\ref{sec:continuous}).

\subsection{What this paper claims, and what it does not}\label{sec:claims}

\begin{enumerate}[label=\arabic*.]
\item \emph{The theorems are \Gacs's.} We claim no new theorem about cellular automata as far as Theorems~A and~D are concerned, and the idea of the proof is that of~\cite{Gacs2001}. Theorem~E is not stated there. It is a modest addition, which follows from Theorems~A and~D by an elementary estimate for early times.
\item \emph{The statements are his Theorems~3.1 and~3.2.} Theorem~A is the statement of Theorem~3.1 for infinite space, for a class of noise which includes his. Theorem~D is Theorem~3.2, which is stated for infinite space only, with an explicit function of the time. What Theorem~3.1 says about finite space is Theorem~B, and here our statement differs from the printed sentence: it contains the time as a factor, and a further term. Section~\ref{sec:rings} gives the reasons. Appendix~\ref{app:audit} is written for readers who want to compare the statements.
\item \emph{The machine is a variant of his.} For a computer every detail of the construction has to be fixed, and in doing this we changed the automaton in many places, sometimes for convenience and sometimes because we could not complete the argument otherwise. The changes are listed in Appendix~\ref{app:departures}.
\item \emph{Two steps have a new proof.} The first is Lemma~21.11, the growth of the first colonies. We could not complete the printed argument for it; Section~\ref{sec:obstruction} explains where the difficulty lies. We changed the rule for the contest of the germs and proved growth for the changed rule (Section~\ref{sec:growth}). The second is the last part of the proof of Theorem~D (Section~\ref{sec:continuous}).
\item \emph{The printed rule for the contest.} We do not know whether the machine works with the printed comparison of germs, and expect that it does. Section~\ref{sec:machine} says what we observed. Some auxiliary statements are used with an additional hypothesis or another constant. Appendix~\ref{app:departures} lists them with the reasons.
\item \emph{The other theorems of \cite{Gacs2001}}, on long messages and on computation, are not treated.
\end{enumerate}

We know of no earlier machine-checked proof of these theorems, or of any refutation of the positive rates conjecture.

\subsection{How to read this paper}

Section~\ref{sec:results} contains the definitions and theorems. A reader who only wants to check what has been proved can go from there to Appendices~\ref{app:audit} and~\ref{app:checking}. Sections~\ref{sec:memory} and~\ref{sec:outline} explain how the machine works and how the proof is organized. Section~\ref{sec:changes} lists the main changes. The new mathematics is in Sections~\ref{sec:obstruction} and~\ref{sec:growth}, with complete proofs of the combinatorial part in Appendix~\ref{app:growth}, in Section~\ref{sec:rings} on finite space, and in Section~\ref{sec:continuous} on continuous time and on Theorem~E. Section~\ref{sec:formal} is about the Lean files, and Section~\ref{sec:ai} about the use of AI.

Names in typewriter font such as \lean{Follow.follow} are those of declarations in the release. For readability we leave out leading parts of long names. Page and item numbers without a reference are those of the 2024 revision of~\cite{Gacs2001}.

\section{The model and the results}\label{sec:results}

This section fixes every notion needed to read the theorems. Page numbers refer to the 2024 revision of \Gacs's paper~\cite{Gacs2001}. The definitions below are those of the Lean file \texttt{Paper/Statements.lean}, which imports the library Mathlib and nothing else. Those for continuous time are in a second file, \texttt{Paper/ContinuousStatement.lean}, which imports the first one and Mathlib. Appendix~\ref{app:audit} sets the printed text, our reading and the Lean text side by side.

\subsection{Rules and histories}

A \emph{local state} is a string of $q$ bits, so the state set is $S=\{0,1\}^q$. The \emph{space} $\Lambda$ is either the line $\Z$ or the ring $\Z_N$ of $N$ cells. A \emph{history} is a map $\eta\colon \Lambda\times\N\to S$, and $\eta(x,n)$ is the state of the cell $x$ at the time $n$. The cell $x$ at time $n$ sees the \emph{context}
\[
  \eta[x,n]=\bigl(\eta(x-1,n),\,\eta(x,n),\,\eta(x+1,n)\bigr)\in S^3 .
\]
A \emph{transition matrix} $P$ gives, for each context $r\in S^3$, a probability distribution $P(r,\cdot)$ on $S$. A \emph{trajectory} of $P$ with the starting state $a\in S$ is a random history with $\eta(x,0)=a$ for every $x$ (almost surely) such that, given the past up to time $n$, the states $\eta(x,n+1)$ of finitely many cells are independent and have the laws $P(\eta[x,n],\cdot)$. Here and below the past through $n$ includes the entire row at $n$. We use the product $\sigma$-algebra on histories. The finite-dimensional distributions above determine the trajectory law.

\subsection{Noise}

Fix $\eps>0$. The simplest form of noise replaces $P$ by a matrix $Q$ with
\begin{equation}\label{eq:near}
  |Q(r,y)-P(r,y)|\le\eps\qquad\text{for all } r\in S^3,\ y\in S,
\end{equation}
once and for all, and runs $Q$ instead. We use this entrywise convention for perturbations of a fixed matrix. Definition~3.1 of~\cite{Gacs2001} extends memory to probabilistic rules by analogy, leaving the precise noise class to be specified.

\Gacs\ also allows an ``adversary'' (\pp{19}), who may use the whole past of the history to choose the noise. We use the following form. For $B\subseteq S$ write $P(r,B)=\sum_{y\in B}P(r,y)$.

\begin{definition}[Noisy history]\label{def:noisy}
A random history $\eta$ is a \emph{noisy history of $P$ at level $\eps$, started from $a$}, if $\eta(x,0)=a$ for all $x$ almost surely, and if the following holds for every time $n$, every finite set $X$ of cells, every choice of sets $A_x(r)\subseteq S$ $(x\in X,\ r\in S^3)$, and every event $H$ decided by the history up to time $n$:
\begin{equation}\label{eq:noisy}
 \Pro\bigl(H\cap\{\eta(x,n+1)\in A_x(\eta[x,n])\ \text{for all }x\in X\}\bigr)
 \le \int_H \prod_{x\in X}\min\bigl(1,\;P(\eta[x,n],A_x(\eta[x,n]))+\eps\bigr)\,d\Pro .
\end{equation}
\end{definition}

The bound applies to simultaneous tests on distinct cells, conditional on any past of positive probability. It allows dependence between cells. For example, two fair output bits can be identical at a given step when $\eps=\tfrac14$. Each specified pair has probability at most $\tfrac12$, below the permitted $(\tfrac12+\tfrac14)^2$. Tests that leave one of the two sites unrestricted obey the marginal bound. The remaining cells can be drawn independently and fairly. Section~\ref{sec:prices} explains why products of certain bounds are still available.

The following facts specify the relation to other noise models.
\begin{enumerate}[label=(\roman*)]
\item Every trajectory of a $Q$ satisfying \eqref{eq:near} is noisy for $P$ at level $2^q\eps$. Indeed $Q(r,B)\le P(r,B)+|B|\eps$ for each $B\subseteq S$. Passing to a fixed perturbed matrix therefore changes the admissible threshold and the constant in the error estimate.
\item Suppose $P$ is deterministic with output $\Tr(r)$ and $0\le\eps\le1$. Then \eqref{eq:noisy} is equivalent to the following reading of Definition~2.19. Conditional on the past through $n$, the probability that $k$ specified distinct cells all violate $\Tr$ at step $n+1$ is at most $\eps^k$ (\lean{noisy\_iff\_perturbed}). The inclusion of the predecessor row matters. A filtration generated solely by intervals that omit that row can give different conditional probabilities.
\item The process may also use hidden information. If the same bounds hold when conditioning on information that includes the visible past, they hold for the visible history by restriction (\lean{noisy\_of\_hidden}).
\item For every $P$, $a$ and $\eps\ge0$ noisy histories exist on the line and on every ring (\lean{noisy\_exist}).
\end{enumerate}

\subsection{Memory}

A \emph{field} $F$ is a choice of $d\ge1$ of the $q$ bit positions, and $\rd_F(a)\in\{0,1\}^d$ is the content of these positions in the state $a$. The field is what stores the message.

\Gacs's Definition~3.1 says that a rule remembers $F$ if for each message $s$ there is a starting configuration from which, for all $x$ and $t$, the probability of $\rd_F(\eta(x,t))\ne s$ is less than $f(t)+O(\eps)$, with $f(t)\to0$. It does so \emph{in a self-organizing way} if the starting configurations can be chosen homogeneous, that is, with the same state in every cell. Theorem~3.1 (\pp{20}) states that this is possible, with $f(t)=t^{-c_1}$ for any given $c_1>1$.

\begin{thmA}
For every $c>1$ there are $q$, $d$, a transition matrix $P$ on $\{0,1\}^q$, a field $F$ of $d$ bits, and constants $C>0$, $0<\delta\le1$ with the following property. For every message $s\in\{0,1\}^d$ there is a state $a$ with $\rd_F(a)=s$ such that for every $0<\eps\le\delta$ and every noisy history $\eta$ of $P$ on $\Z$ at level $\eps$ started from $a$,
\begin{equation}\label{eq:A}
 \Pro\bigl(\rd_F(\eta(x,n))\ne s\bigr)<n^{-c}+C\eps\qquad\text{for all }x\in\Z,\ n\ge1 .
\end{equation}
The same matrix and field have this property, with possibly different constants $C$, $\delta$ and starting states, when ``noisy history of $P$ at level $\eps$'' is replaced by ``trajectory of $Q$'' for any matrix $Q$ satisfying \eqref{eq:near}; and such trajectories exist.
\end{thmA}

This is our formulation of the infinite-space part of Theorem~3.1. Its error bound is pointwise in $x,n$. It permits errors elsewhere in the row and at other times. For finite space \Gacs\ adds a sentence (\pp{21}) with the bound $\eps^{h_0(N,c_2)}$, where
\begin{equation}\label{eq:h0}
 h_0(N,c)=c^{\sqrt{\log N}}.
\end{equation}
Read as a bound for a wrong value at time $t$, this cannot hold for all $t$; see Section~\ref{sec:rings}. We prove the following instead.

\begin{thmB}
For every $c>1$ there are $q$, $d$, $P$, $F$, constants $C>0$, $0<\delta\le1$, $c_2>1$ and $N_0\ge1$, and for every message $s$ a state $a$ with $\rd_F(a)=s$, such that for all $0<\eps\le\delta$:
\begin{enumerate}[label=(\alph*)]
\item every noisy history of $P$ on $\Z$ at level $\eps$ started from $a$ satisfies \eqref{eq:A};
\item for every $N\ge N_0$, every noisy history of $P$ on the ring $\Z_N$ at level $\eps$ started from $a$ satisfies
\begin{equation}\label{eq:B}
 \Pro\bigl(\rd_F(\eta(x,n))\ne s\bigr)<n^{-c}+C\eps+C\,N^{-c}+C\,n\,\eps^{h_0(N,c_2)}
 \qquad\text{for all }x\in\Z_N,\ n\ge1 .
\end{equation}
\end{enumerate}
\end{thmB}

One matrix, one field, one starting state per message and one set of constants serve the line and all large rings. The rule receives no information about $N$. In particular, put $h=h_0(N,c_2)$. For $0<\eps<1$ in the allowed range,
\begin{equation}\label{eq:horizon}
  1\le n\le\eps^{1-h}\quad\Longrightarrow\quad
  \Pro\bigl(\rd_F(\eta(x,n))\ne s\bigr)<n^{-c}+CN^{-c}+2C\eps .
\end{equation}
Indeed $n\eps^h\le\eps$ (\lean{ring\_memory}). For fixed $\eps$ this horizon is exponential in $h$. Its dependence on $\eps$ matters if the noise level is allowed to vary. In our construction $c_2$ is so close to $1$ that $h$ exceeds $2$ only for enormous $N$ (Appendix~\ref{app:constants}).

\subsection{Positive rates}

A rule has \emph{positive rates} if all entries of its matrix are positive. The positive rates conjecture said that in one dimension such a rule always forgets its start; for the history see \cite{Liggett1985,Gray2001}. It was refuted by \Gacs~\cite{Gacs1986,Gacs2001}. Its negation has recently been posed as a problem for formal proof, Problem~18 of the first round of the Mathathon~\cite{Mathathon}. We prove the exact statement of the official file.

\begin{corC}
There are a number $k$ and a one-dimensional nearest-neighbour rule on $k$ states with positive rates which has two different invariant probability measures on $\{1,\dots,k\}^{\Z}$.
\end{corC}

\begin{proof}[Proof from Theorem A]
Use the fixed-matrix part of Theorem~A with $c=2$ and its constants $C,\delta$. Choose $0<\eps\le\delta$ with $C\eps<1/8$. The matrix $Q=(1-\eps)P+\eps U$, with $U$ uniform on $S$ in every context, is strictly positive and satisfies \eqref{eq:near}. Choose two distinct messages $s,s'$ and start $Q$ in turn from their respective homogeneous rows. Let $\nu_n,\nu'_n$ be the laws of the rows at time $n$. For the cylinder $E=\{\xi:\rd_F(\xi(0))=s\}$, the error bound gives $\nu_n(E)\ge3/4$ and $\nu'_n(E)\le1/4$ for all sufficiently large $n$.

Write $K$ for the one-step kernel of $Q$. The space $S^{\Z}$ is compact and metrizable, so the averages $\bar\nu_m=m^{-1}\sum_{n<m}\nu_n$ have a weak limit point $\mu$. The kernel sends continuous cylinder functions to continuous cylinder functions by locality. For any such function $f$,
\[
   \bar\nu_m(Kf)-\bar\nu_m(f)=\frac{\nu_m(f)-\nu_0(f)}{m}\longrightarrow0 .
\]
Thus $\mu K=\mu$, since cylinders determine a probability measure. The same holds for a limit point $\mu'$ of the second sequence of averages. The cylinder $E$ is both open and closed, so the bounds pass to the limits. Hence $\mu(E)\ge3/4$ and $\mu'(E)\le1/4$.
\end{proof}

\subsection{Continuous time}\label{sec:rates}

In continuous time each cell changes its state at random moments. A \emph{transition rate matrix} $R$ gives for each context $r=(r_{-1},r_0,r_1)\in S^3$ and each state $y$ a rate $R(r,y)\ge0$, with $R(r,r_0)=0$: a cell which sees the context $r$ jumps to $y$ at the rate $R(r,y)$ (Definition~2.16). \Gacs\ defines the process by a limit (\pp{18}), and we follow him. Let $\delta>0$ be so small that $\delta\sum_yR(r,y)<1$ for all $r$. The \emph{sliced} matrix is
\begin{equation}\label{eq:slice}
  R_\delta(r,y)=\delta R(r,y)\quad(y\ne r_0),\qquad R_\delta(r,r_0)=1-\delta\sum_yR(r,y).
\end{equation}

\begin{definition}[Process with rates $R$]\label{def:process}
A random map $\eta\colon\Z\times[0,\infty)\to S$ is a \emph{process with the rates $R$, started from $a$}, if the following holds for every sequence $\delta_k\to0$ of such time steps and trajectories $\eta_k$ of $R_{\delta_k}$ on $\Z$ with the starting state $a$. For any finitely many places and times $(x_i,t_i)$, the joint law of the states $\eta_k(x_i,\lfloor t_i/\delta_k\rfloor)$ converges to that of the states $\eta(x_i,t_i)$.
\end{definition}

Such a process exists for all rates $R$ and all states $a$ (\lean{process\_exists}), and the joint laws of its values at finitely many places and times are determined by $R$ and $a$ (\lean{process\_unique}). The rates $R'$ are an \emph{$\eps$-perturbation} of $R$ if $|R'(r,y)-R(r,y)|<\eps$ for all $r$ and $y$ (Definition~2.20). So the perturbed process is again one with fixed rates.

\begin{thmD}
For every $c>0$ there are $q$, $d$, a transition rate matrix $R$ on $\{0,1\}^q$, a field $F$ of $d$ bits, and constants $C>0$, $\delta>0$ with the following property. For every message $s\in\{0,1\}^d$ there is a state $a$ with $\rd_F(a)=s$ such that for every $0<\eps\le\delta$, every $\eps$-perturbation $R'$ of $R$ and every process $\eta$ with the rates $R'$ started from $a$,
\begin{equation}\label{eq:D}
 \Pro\bigl(\rd_F(\eta(x,t))\ne s\bigr)<t^{-c}+C\eps\qquad\text{for all }x\in\Z,\ t>0 .
\end{equation}
Moreover $\eta(x,0)=a$ for all $x$ almost surely, and such processes exist.
\end{thmD}

This is Theorem~3.2 of~\cite{Gacs2001}, a statement on infinite space, with the self-organizing form of Definition~3.1: one matrix, one field and one function $f$ for all messages and all small $\eps$. The printed theorem does not name the function; here it is $f(t)=t^{-c}$.

\subsection{All times at once}

The bounds \eqref{eq:A} and \eqref{eq:D} say nothing at early times. For $n=1$ the right side of \eqref{eq:A} exceeds $1$, however small $\eps$ is. This leaves the question whether the error is small at \emph{every} time if the noise is small. It is.

\begin{thmE}
Let $0<\beta<1$.
\begin{enumerate}[label=(\alph*)]
\item There are $q$, $d$, a transition matrix $P$ on $\{0,1\}^q$, a field $F$ of $d$ bits and $\delta>0$, and for every message $s$ a state $a$ with $\rd_F(a)=s$, such that for all $0<\eps\le\delta$
\begin{equation}\label{eq:E}
 \Pro\bigl(\rd_F(\eta(x,n))\ne s\bigr)\le\eps^{\beta}\qquad\text{for all }x\in\Z,\ n\ge0,
\end{equation}
for every noisy history $\eta$ of $P$ on $\Z$ at level $\eps$ started from $a$, and for every trajectory on $\Z$, started from $a$, of any matrix $Q$ satisfying \eqref{eq:near}.
\item There are $q$, $d$, a transition rate matrix $R$ on $\{0,1\}^q$, a field $F$ of $d$ bits and $\delta>0$, and for every message $s$ a state $a$ with $\rd_F(a)=s$, such that for all $0<\eps\le\delta$, every $\eps$-perturbation $R'$ of $R$ and every process $\eta$ with the rates $R'$ started from $a$, the probability of $\rd_F(\eta(x,t))\ne s$ is at most $\eps^\beta$ for all $x\in\Z$ and $t\ge0$.
\end{enumerate}
\end{thmE}

The rule depends on $\beta$, but not on $\eps$. The bound holds for each site and time separately. It is not a bound for the event that an error ever occurs. We do not have the exponent $\beta=1$, and no single rule for all $\beta<1$. The proof is in Section~\ref{sec:early}.

\subsection{Remarks on the statements}

\emph{Order of the choices.} In Theorems~A, B and~D the exponent $c$ comes first, and in Theorem~E the exponent $\beta$; then the rule, the field and the constants, then the message, then the noise level, then the noise. The rule does not depend on the noise level or on the message.

\emph{Constants.} The proofs give explicit constants, but they are astronomical. For example, a cell of the machine has more than $2^{2^{202}}$ states. Appendix~\ref{app:constants} gives bounds for the main ones. Nothing here says that the machine is practical or gives a realistic noise level.

\emph{Size of the message.} The message is one fixed string of $d$ bits, the same in every cell. In our construction $d=1$: the message is the colour of Section~\ref{sec:selforg}, one bit. Storing a different symbol in each cell, and computing, are the subjects of other theorems of \Gacs\ which are not treated here.

\emph{The case $n=0$.} At $n=0$ the reading is correct by the choice of $a$. The formula $n^{-c}$ makes sense from $n=1$ on.

\emph{Rates which are zero.} Consider the rates $R(r,y)$ with $y\ne r_0$; those with $y=r_0$ are zero by definition. For the perturbed matrices $R'$ of Theorem~D they may all be positive. For $R$ itself they are not: in each context only one or two of them differ from zero. This cannot be avoided. If they were all at least $\varrho>0$, then at each time $t\ge1$ a cell would show a wrong message with a probability above some bound which depends only on $R$, since it could have jumped there during the last unit of time and stayed. For $R'=R$ this contradicts \eqref{eq:D} when $\eps$ is small and $t$ is large. The same holds for the matrix $P$ of Theorem~A: if all its entries were at least $\varrho>0$, the error would be at least $\varrho$ at each time $n\ge1$. The perturbed matrices $Q$ may be positive. (This remark is not part of the formal proof.)

\emph{Randomness of the rule.} The rule is itself probabilistic. It needs coins to break the symmetry of a homogeneous start. Those coins are part of $P$, and the noise is added to them.

\section{How the machine remembers}\label{sec:memory}

This section describes the mechanism without proofs. The idea is due to Kurdyumov~\cite{Kurdyumov1978} and Tsirelson~\cite{Tsirelson1978}, and its realization to \Gacs~\cite{Gacs1986,Gacs2001}. A longer introduction is Gray's guide~\cite{Gray2001}.

\subsection{Why one dimension is hard}

Suppose that every cell stores one bit, that almost all cells store $0$, and that a long interval of cells stores $1$ by an unlikely accident. A cell at the border of the interval sees zeros on one side and ones on the other. Nothing in its neighbourhood tells it which of the two is the island and which is the sea. In two dimensions a simple local rule of Toom~\cite{Toom1980} eats every finite island from its corner. In one dimension an interval has no corner. The knowledge of what is large and what is small has to come from an organization of the cells, and that organization is itself made of cells which fail.

\subsection{Colonies}\label{sec:colony-scales}

Take $Q$ consecutive cells and let them work together as one \emph{colony}. Each cell knows its address $0,\dots,Q-1$ in the colony and its age, that is, how far the colony has got in its current work period. Over a work period with nominal length $U$ the colony
\begin{enumerate}[label=\arabic*.]
\item collects the information of the two neighbouring colonies, through mail tracks which run along the cells;
\item computes, with its cells as the tape of a computer, what a single cell would do next if it saw what the three colonies store together;
\item writes the result back, encoded redundantly.
\end{enumerate}
So a colony behaves like a cell of a second automaton, with cells $Q$ times as wide. The simulated step takes a time between specified lower and upper bounds. Neighbouring colonies may reach the same age at different times. If the simulated automaton is of the same kind as the simulating one, the colonies form colonies in their turn, and so on (Figure~\ref{fig:colonies}). In \Gacs's construction each level $k$ has its own colony size $Q_k$ and period $U_k$, both of which grow with $k$. In our version $Q_k=R^{k+1}$ as in print, and $U_k$ is of the order of $R\,Q_k\,a^{k+1}$, with a constant which depends on the length of the program. Here $a$ and $R$ are large integers fixed by the exponent $c$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm]
 \draw[fill=soft] (0,24) rectangle (108,30);
 \node[font=\footnotesize] at (54,27) {one cell of level 3};
 \foreach \i in {0,...,5} {\draw[fill=soft!55] (18*\i,12) rectangle (18*\i+18,18);}
 \node[font=\footnotesize] at (27,15) {level 2};
 \foreach \i in {0,...,35} {\draw (3*\i,0) rectangle (3*\i+3,6);}
 \foreach \i in {6,...,11} {\draw[fill=softwarm] (3*\i,0) rectangle (3*\i+3,6);}
 \draw[gray] (0,24)--(0,18) (108,24)--(108,18);
 \draw[gray] (18,12)--(18,6) (36,12)--(36,6);
 \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (18,-1.5)--(36,-1.5) node[midway,below=4pt,font=\footnotesize]{a colony of $Q_1$ cells};
 \node[right,font=\footnotesize] at (109,3) {level 1};
\end{tikzpicture}
\caption{Colonies within colonies (schematic, with six cells to a colony). A colony of level-1 cells acts as one cell of level 2, and a colony of these as one cell of level 3. Only the cells of level 1 exist physically.}
\label{fig:colonies}
\end{figure}

\subsection{Why errors become rare}\label{sec:islands}

The relevant unit of damage is a small region of space and time. Faults within it may leave arbitrary states. In a protected colony the cells outside an isolated damaged region can restore the structure, and redundancy permits the recovery of the stored information. We discuss the conditions on the surrounding colony in Section~\ref{sec:outline}.

For damage to persist at the next level a window must contain suitably separated lower-level damage. We can cover the possible locations by a constant times $Q_kU_k$ smaller windows. Counting pairs gives a square, provided that we can multiply the bounds for disjoint windows. Section~\ref{sec:prices} gives the product rule. For levels $k=1,2,\ldots$ the estimates use a small auxiliary parameter $\alpha>0$ and the recurrence
\begin{equation}\label{eq:square}
  E_1(\alpha)=4\alpha,\qquad
  E_{k+1}(\alpha)=676^2\bigl(Q_kU_k E_k(\alpha)\bigr)^2 .
\end{equation}
Here $E_k$ is an upper estimate. The actual noise need not produce faults at a prescribed frequency. For sufficiently small $\alpha$, the squaring compensates for the growth of the windows and gives
\begin{equation}\label{eq:error}
  E_k(\alpha)\le (4\alpha)^{\,2^{k-2}+2^{(k-3)/2}}
  \qquad(k\ge1).
\end{equation}
This is the exponent of (11.10) (\lean{Eleven.estimate1110}). The distinction between $\alpha$ and the noise level $\eps$ matters for the estimate on a ring (Section~\ref{sec:rings}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm]
 \fill[soft!50] (0,0) rectangle (100,40);
 \foreach \i in {0,20,...,100} {\draw[gray!60] (\i,0)--(\i,40);}
 \draw (0,0) rectangle (100,40);
 \fill[warm] (27,8) rectangle (30,11);
 \fill[softwarm] (25.5,11)--(31.5,11)--(29.2,17)--(27.8,17)--cycle;
 \draw[<-,font=\footnotesize] (30.5,9.5)--(106,9.5) node[right]{small damage};
 \draw[<-,font=\footnotesize] (31,14)--(106,14) node[right]{repair};
 \fill[warm] (65,19) rectangle (68,22);
 \fill[warm] (73,23) rectangle (76,26);
 \fill[pattern=north east lines,pattern color=warm] (60,26) rectangle (80,36);
 \draw[warm] (60,26) rectangle (80,36);
 \draw[<-,font=\footnotesize] (80.5,31)--(106,31) node[right]{damage of the next level};
 \draw[->] (-4,0)--(-4,40) node[midway,left,font=\footnotesize]{time};
 \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (20,-1.5)--(40,-1.5) node[midway,below=4pt,font=\footnotesize]{one colony};
\end{tikzpicture}
\caption{Damage and repair (schematic). A single isolated cluster is removed by the passage to the next level. Two nearby clusters with the required separation can leave damage at that level.}
\label{fig:damage}
\end{figure}

Removing an island in the definition of higher-level damage creates a proof obligation. In the protected space-time window, the machine must still perform the update required by the next level. This includes cases where some of the original colony has been destroyed and cells with spurious addresses occupy the gap.

\subsection{Self-organization}\label{sec:selforg}

In the construction of 1986 the starting configuration already contained the infinite hierarchy of colonies. In the 2001 paper every cell starts in the same state, and the hierarchy builds itself. The cells of a level which do not yet belong to a colony are \emph{germ cells}. Groups of them, called germs, try to grow to the length of several colonies. A germ that succeeds turns into colonies, which are then the germ cells of the next level. Since a homogeneous row has no distinguished place, the first step must break the symmetry by coin tosses, and neighbouring germs must fight for the space between them. This fight is the subject of Sections~\ref{sec:obstruction} and~\ref{sec:growth}.

The message is a colour. The initial row has this colour everywhere. The proof traces the colour of a cell through its ancestors and the hierarchy. For a reading at time $t$, choose a level $k$ whose allotted time for organization has elapsed. There are two contributions to the error.
\begin{itemize}
\item A suitable strip at level $k$ may have failed to organize in time. This possibility arises even without noise, since the construction uses coins. The failure probability decreases exponentially in $k^2$, while the logarithm of the allotted time grows at most quadratically in $k$. The choices of parameters yield the term $t^{-c}$.
\item Damage on the route from that strip down to the observed cell may spoil the reading. The sum of the corresponding bounds is $O(\eps)$.
\end{itemize}

\section{Outline of the proof}\label{sec:outline}

We number the levels from $1$, as \Gacs\ does. The Lean files number them from $0$.

\subsection{The chain}

The proof of Theorem~A is a chain of implications from one level to the next, closed by an estimate at a single level. Table~\ref{tab:chain} gives each link, its place in the text, and whether we follow the printed argument.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}L{0.27\textwidth}L{0.36\textwidth}L{0.29\textwidth}@{}}
\toprule
Link & What it says & Relation to \cite{Gacs2001}\\
\midrule
Damage (\S10) & After the isolated islands are deleted, the price of an upper damage window obeys \eqref{eq:square} & Same argument; the deletion rule has larger constants\\[2pt]
Paths and attribution (\S\S15--16) & Away from damage each live cell is traced back to a colony or germ & Same plan; the paths, the rule for gaps, and several constants are changed\\[2pt]
Healing (\S17) & A colony hit by one island is whole again after a bounded time & Same plan; the rule has more cases\\[2pt]
Mail and computation (\S\S18--19) & The colony reads its neighbours and computes the next state correctly & Same plan; the coding, the receiver and the program are made explicit\\[2pt]
Simulation (\S20) & Hence a colony obeys the rule of the next level outside damage & For the observations used here\\[2pt]
Growth (21.9--21.11) & Near each place a colony of the next level appears in time, except with small probability & \emph{New argument} for a changed rule; Sections~\ref{sec:obstruction}, \ref{sec:growth}, Appendix~\ref{app:growth}\\[2pt]
Colour (21.12--21.13) & All these colonies inherit the colour of the start & Same plan; the rule stores two more marks at a gap\\[2pt]
One level up (21.14) & The next level is organized except with probability $\sigma_{k+1}$ & Same recursion; the prices are predetermined (\S\ref{sec:prices})\\[2pt]
End (\S21.4) & Theorem~A from one well-chosen level & Same argument\\[2pt]
Rings (\S21.4, second part) & Theorem~B & Same idea; corrected statement, Section~\ref{sec:rings}\\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{The links of the proof.}\label{tab:chain}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=5mm and 7mm,every node/.style={font=\footnotesize},
 box/.style={draw,rounded corners=1pt,align=center,inner sep=4pt,fill=white},
 new/.style={box,fill=softwarm,draw=warm},ar/.style={-{Latex[length=2mm]},gray!80!black}]
 \node[box](sim){simulation of one level\\ \texttt{Base.physical}};
 \node[new,right=of sim](grow){growth\\ \texttt{Race.blockGrowth}};
 \node[box,right=of grow](hue){colour of new colonies\\ \texttt{Frontier.originTraceProved}};
 \node[box,below=9mm of grow](lift){one level up\\ \texttt{Lift21.blockedTarget}};
 \node[box,left=of lift](thA){line estimate\\ \texttt{Gacs.theorem31}};
 \node[new,right=of lift](ring){rings: unrolled law, last level\\ \texttt{RingRace.full\_grow}};
 \node[box,below=9mm of thA](cor){Corollary C};
 \node[box,below=9mm of ring](thB){line and ring estimates\\ \texttt{Gacs.theorem31\_with\_rings}};
 \draw[ar](sim)--(lift);\draw[ar](grow)--(lift);\draw[ar](hue)--(lift);
 \draw[ar](lift)--(thA);\draw[ar](lift)--(ring);\draw[ar](thA)--(cor);\draw[ar](ring)--(thB);
\end{tikzpicture}
\caption{Mathematical dependencies, with selected Lean declarations. Shading marks the change to growth and the treatment of rings. The formal presentation of Theorems~A and~B shares a single matrix (\texttt{Memory.one\_matrix}).}
\label{fig:depend}
\end{figure}

\subsection{Damage and lawful cells}

A \emph{robust medium} in the sense of \Gacs\ describes the behaviour required of a level. Its cells have spatial extent, upper and lower bounds on the time between switches, and a rule that applies outside specified damage regions. The proof must bound damage events and the bias of the coins used in making decisions. Isolation of a fault can depend on later damage, so the proof must also specify what information is available when a decision is made.

The amplifier argument of \S11 connects consecutive levels. On a suitable history we decode a colony as a cell of the next level. The deterministic work in \S\S12--20 is to show that this cell carries out the required transitions under the stated local conditions. Inside a damaged region even the addresses and clocks may be wrong. Outside it, local observations must suffice for recovery. The probabilistic work includes \eqref{eq:square} and the control of the choices made during growth. We prove the implications needed for the memory estimates. Appendix~\ref{app:departures} records limitations on the comparison with the general amplifier of~\cite{Gacs2001}.

\subsection{Paying for adaptively chosen events}\label{sec:prices}

In Definition~7.10 (\pp{64}) a \emph{strong trajectory} must satisfy (7.11) for disjoint, adaptively chosen tests. The difficulty is the assertion in Propositions~7.11 and~7.12 that the indicated trajectories have this property. An early outcome can determine the bound selected for a later test. Appendix~\ref{app:departures}, item~T3, gives the obstruction. In the growth argument we fix the prices before making the choices.

Fix a history through time $n$. For a rectangle $A$ testing finitely many coordinates of the next row, let $b(A)$ be the product on the right of \eqref{eq:noisy}, evaluated at this history. Define
\[
  \mathcal U(f)=\sup_{\nu}\int f\,d\nu,\qquad
  \nu(A)\le b(A)\quad\text{for every such rectangle }A .
\]
The supremum is over nonnegative measures on the next row. The empty test gives total mass at most one. Allowing mass below one will be useful.

A \emph{budget} of price $p$ is a nonnegative measurable process $D_n$ determined by the history through $n$, with $D_0=p$. Its next value may read only the new sites in a specified region. At \emph{every} history, regarding $D_{n+1}$ as a function of the next row, it satisfies $\mathcal U(D_{n+1})\le D_n$. It \emph{pays for} $E$ if, from some fixed date on, $D_n\ge1$ on $E$. Iterating the conditional bound then gives $\Pro(E)\le p$. In an allocation to a smaller region depending on the history, the restriction on which new sites are read must hold for every possible replacement of the next row.

\begin{lemma}[\lean{Seven.allocated\_product}]\label{lem:budget}
Suppose finitely many budgets of fixed prices $p_i$ have a common outer region. If their allocations are pairwise disjoint on each history, their product is a budget of price $\prod_i p_i$.
\end{lemma}

\begin{proof}
Fix the history. For nonnegative measurable functions $f,g$ reading disjoint sets of sites $U,V$ of the next row, we show
$\mathcal U(fg)\le\mathcal U(f)\mathcal U(g)$.
To bound a function reading only $V$, it suffices to check the rectangle bounds on $V$. One can fill the other sites independently from the unperturbed rule without changing the integral.

Let $\nu$ satisfy all rectangle bounds. For a rectangle $A$ on $U$ with $b(A)>0$, the restriction $\nu|_A/b(A)$ satisfies the bounds on $V$, since $b(A\cap B)=b(A)b(B)$ for rectangles $B$ there. Thus
$\int_A g\,d\nu\le b(A)\mathcal U(g)$.
This also holds for $b(A)=0$. Consequently the measure $g\,d\nu/\mathcal U(g)$ satisfies the bounds on $U$ when $0<\mathcal U(g)<\infty$. Integrating $f$ gives the desired inequality. A zero upper integral means the function vanishes almost everywhere for every allowed measure. The remaining infinite case is immediate. Apply this argument at each step and take finite products (\lean{Wide.upper\_mul}).
\end{proof}

The product bound uses the whole family of rectangle tests. General supermartingale bounds under a single joint law would not justify this step.

\subsection{From one level to the next}

Let $k$ be the level, starting at $1$, and put $\kappa=(2c+17)\log R$. We reserve the bounds
\[
  \sigma_k=2e^{-\kappa(k+2)^2},\qquad
  \theta_k=e^{-\kappa(k+3)^2}.
\]
A level-$(k+1)$ strip can fail through damage, through two suitably separated failed strips of level $k$, or through insufficient growth. The numerical inequality used to carry the induction is
\begin{equation}\label{eq:sigma}
  L_k(\alpha)+(3C_1 Q_k\,\sigma_k)^2+\theta_k
     \ \le\ \sigma_{k+1}.
\end{equation}
Here $L_k$ pays for the damage windows of the step, $3C_1Q_k$ bounds the number of positions to be tested, and $\theta_k$ is the allowance for growth. A single bad strip can be filled from the other side. For a pair one uses Lemma~\ref{lem:budget} before summing over positions. The numerical comparison is \lean{Lift21.recursion}. The inequality expresses how three costs fit inside a preassigned bound.

\subsection{The end}\label{sec:end}

For a reading at time $t$ the proof chooses a level $k$ by the organization times of consecutive levels. The scale estimates bound $\log t$ in terms of $(k+2)^2\log R$. The choice of $\kappa$ ensures that the price of the failed strip is at most $t^{-c}$. If the strip is organized with the right colour, a wrong reading at $(x,t)$ requires damage in one of the windows on the descent to the observed cell. The estimates for these windows retain a factor proportional to $\eps$ and the other factors are summable in the level. This gives \eqref{eq:A}.

\section{What we changed}\label{sec:changes}

The formalization preserves the hierarchical construction of \cite{Gacs2001} and changes several local rules and supporting arguments. Appendix~\ref{app:departures} records the departures we identified. Theorems~A and~B ask for existence of a matrix $P$, so a construction with modified rules can establish these statements. Each comparison with a printed claim depends on the precise reading specified there.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={font=\footnotesize},
 b/.style={draw,minimum height=9mm,align=center,inner sep=2pt,text width=22mm}]
 \node[b,fill=white](a) at (0,0){models\\ \S\S2--4};
 \node[b,fill=softwarm](c) at (26,0){codes\\ \S\S4--5};
 \node[b,fill=warm!45](t) at (52,0){trajectories\\ \S7};
 \node[b,fill=softwarm](s) at (78,0){simulation\\ \S\S8--9};
 \node[b,fill=softwarm](d) at (104,0){damage\\ \S10};
 \node[b,fill=softwarm](p) at (0,-14){parameters\\ \S11};
 \node[b,fill=warm!45](r) at (26,-14){rule\\ \S\S12--14};
 \node[b,fill=softwarm](g) at (52,-14){gaps, healing\\ \S\S15--17};
 \node[b,fill=warm!45](k) at (78,-14){program\\ \S\S18--20};
 \node[b,fill=warm](o) at (104,-14){growth\\ \S\S14.4, 21};
 \draw[fill=white] (6,-25) rectangle (10,-22); \node[right] at (10,-23.5){as printed};
 \draw[fill=softwarm] (32,-25) rectangle (36,-22); \node[right] at (36,-23.5){details};
 \draw[fill=warm!45] (56,-25) rectangle (60,-22); \node[right] at (60,-23.5){substantial};
 \draw[fill=warm] (84,-25) rectangle (88,-22); \node[right] at (88,-23.5){new argument};
\end{tikzpicture}
\caption{Where the formal proof departs from the printed one, by sections of \cite{Gacs2001}. The grading is our own judgement.}
\label{fig:map}
\end{figure}

\subsection{Three kinds of departures}

\emph{Readings.} In some places the text admits several readings, for example of the time at which an error is counted. We had to choose, and chose the reading that the later proofs use.

\emph{Added conditions.} Some general statements need a further hypothesis or another constant, for reasons which do not touch the idea. An example is the statement on inverting block codes (4.16--4.17), which needs a marker, that is, a way to recognize the beginning of a block. The addresses provide it in the application. For the assertion that the strong-trajectory inequality (7.11) holds under adaptive choices, Section~\ref{sec:prices} gives the substitute needed here.

\emph{Construction.} The transition rule is given in \cite{Gacs2001} in part by detailed programs (\S\S12--14) and in part by descriptions of what a program should do (\S19). A formal proof needs a definite rule. In writing it, and in proving that it survives damage at every place and time, we changed details in most of the parts, and some of the parts entirely.

\subsection{Changes in the colony rules}\label{sec:colonyrules}

We mention those which a reader who knows the paper will miss first.
\begin{itemize}
\item \emph{Timers.} The delays which protect a cell against acting too early count down from a value set at the event, and a cell which is ready waits for a confirmation. Several constants for island widths and healing times are larger than printed.
\item \emph{Clock adjustment.} When a colony repairs the ages of its cells after damage, neighbouring cells must not correct in opposite directions at the same time. The printed conditions allow this in some configurations. Ours use an exact criterion for the gluing of two parts.
\item \emph{Healing of the centre.} A colony which has lost its middle cell has, according to the printed rule, no neighbour which may offer a new one. We added an inward offer for repair.
\item \emph{End of the work period.} The growth phase of a colony ends a fixed multiple of $Q$ steps before the end of its period, and the retreat of unused arms is organized differently, so that a local strike cannot decide the fate of a whole row.
\item \emph{A cell born into a gap} takes the colour of the cell which made it. Two marks were added which keep in memory that neighbours of a different colour have been seen.
\end{itemize}

\subsection{Changes in the program}

Section~19 of \cite{Gacs2001} describes how a colony reads its neighbours' information and computes. We wrote this program out as a text in a small language of instructions. As in \cite{Gacs2001} (\S9), the text is carried out by an interpreter which runs on the cells of the colony, and a colony can read the text from its own cells. The information is protected by a Reed--Solomon code in packets. Each word from a neighbour is requested several times, a cell of the colony accepts it by a majority of five echoes, and permissions (for growth, for example) are stored in four copies in places far apart. The reason for the additional redundancy is always the same: a single island of damage can hit the reading, the decision or the writing, and the number of copies must be such that in each of these cases a majority survives.

\subsection{Changes in the growth rule}\label{sec:rulechange}

These ten changes concern \S14.4 and \S21 and are connected with the new argument of Section~\ref{sec:growth}. A \emph{home} is a germ with its centre.
\begin{enumerate}
\item Homes are compared by the rank, that is, the number of digits of the size in base $4$, then by the bit (Section~\ref{sec:rank}). Printed: by the four clauses on \pp{137}.
\item A home whose rank is larger by two or more takes cells at any time. In print a germ is protected while it counts its cells; a home which is dwarfed in this way loses this protection. Otherwise small germs which count at different times could hold up a large one.
\item The record of the ends of a home is updated at all ages, not only in the first tenth of a stage, and is kept.
\item A part of a home which has been cut off from the centre decays completely. In print a rest may remain as an exposed germ.
\item A home grows only at a place where its recorded end is the actual end,
\item and it offers new cells only in an early part of its stage; the count for the next stage takes into account all that has been offered. (5 and 6 guarantee that the size shown is the size at the count.)
\item The classes of size used in the timing are powers of $4$ as well.
\item A cell takes over the bit only from the next cell of its own home, and only if this has the same age, or an age larger by one.
\item In the first stage of a home the bit is $0$, and the centre tosses its coin only at the beginning of later stages. In print a coin is tossed at birth too. We changed this because of the following scenario. Between two germs which face each other across one empty place a cell may be born, be killed because its bit is $0$, and be born again, and so on; the number of tosses in such a place has no bound, and no fixed price covers them. This explanation is not machine-checked.
\item A new colony may appear up to $78$ colony widths from the place in question, instead of $25$. The walk of a home in our argument needs this space on one side of a possible hole in the information about colours. The numerical constant $C_2$ in \S21 changes from $756$ to $2264$.
\end{enumerate}

A proof that a new rule works does not show that the old one does not. For item~1 there is the example of Section~\ref{sec:obstruction}, with the restrictions named there. For the other items we have reasons, not examples.

\subsection{Printed results that are used}

Of the numbered results from \S\S16--21, the following occur as steps in the formal proof, in some cases in a changed form: 16.1, 16.3--16.5, 17.2, 18.1, 19.7, 20.1--20.8, 21.3--21.5, 21.7--21.12 (21.9 only inside the new argument) and 21.14. The table in Appendix~\ref{app:audit} gives a Lean name for the main ones. That a step is used means that the final theorem depends on a formal counterpart of it, not that we have proved the printed statement in its full generality. For example, Lemma 21.12 is proved for the hole that can occur in the proof, and not for holes of the size allowed in print.

\section{A row that never settles}\label{sec:obstruction}

The new part of the proof starts from a difficulty in the printed one. This section explains it.

\subsection{The contest of the germs}

Fix a level. A \emph{home} is a germ: a run of consecutive cells with a common centre, in which each cell knows its address relative to the centre. A home may extend up to about $\tfrac52Q$ cells to each side of its centre, and its full size is $5Q$. When a home is full it can start the work of a colony. A home lives in \emph{stages}. A stage which starts at the age $A$ with $m$ cells ends at the age $A+Rm$. In the first tenth of it the home finds its two ends, counts its cells, and spreads the result; the central cell tosses a coin, the \emph{dominant bit}, for the stage. In the rest of the stage the home tries to grow in one direction, taking cells of other homes where it must.

So one needs a rule which decides, when two homes meet, which may take cells from which. The printed rule (\pp{137}) looks at three things. Consider a cell $x$ of a home $G$ and the home $G'$ which attacks $x$, say from the left. If $G$ is still incomplete on its right, then
\begin{enumerate}[label=(\alph*)]
\item $G'$ wins if it is complete on its left;
\item $G'$ wins if its size is more than $\tfrac54$ of the size of $G$;
\item otherwise, if the sizes are within the factor $\tfrac54$, $G'$ wins if its bit is $1$ and the bit of $G$ is $0$.
\end{enumerate}
If both are complete on the respective sides, only the bits count. The rule in the other direction is the mirror image. The motive of (a) is that a home which has finished one side should be able to finish the other.

Lemma~21.11 (\pp{211}) argues as follows. Follow a home of size $L$. Either it soon is replaced by, or grows into, a home of size at least $\tfrac54L$, or it is \emph{stalled} by a neighbour of about the same size. In the second case look at the next few coin tosses of the two homes. With probability at least $2^{-5}$ they are $1$ for the one and $0$ for the other, and then the first home advances, ``so the current step is not a stalling step''. There can be only $O(\log Q)$ steps in which the size grows by the factor $\tfrac54$, so in a long time a colony must appear.

\subsection{The example}

Clause (a) makes the size and the bits irrelevant in some positions, and advancing at one end does not mean becoming larger. Both facts together make progress hard to measure.

Put homes of equal size $5Q-s$, with $2\le s\le Q$ and $Q$ even, side by side without gaps, all complete on the left and lacking $s$ cells on the right. Every home wants to grow to the right. The cell to be taken belongs to a home which is incomplete on its right, and the attacker is complete on its left. So by (a) the attacker wins \emph{whatever the bits are}. All homes gain $s$ cells on the right, and each loses $s$ cells on the left to its left neighbour. Now they are complete on the right and lack $s$ cells on the left, and in the next stage everything happens in the other direction. After two stages the arrangement of addresses returns to its starting position (Figure~\ref{fig:row}). The bits may be different.

\begin{figure}[ht]
\centering
\input{fig-row}
\caption{The repeating row, computed from the model of Proposition~\ref{prop:row} with $Q=8$ and $s=8$: five homes on a cyclic row of 160 cells, during six stages. The shades distinguish the homes, and the white labels show the dominant bits, which were drawn at random. The homes only shift to and fro. This is the simplified model with a common clock, not a simulation of the full automaton.}
\label{fig:row}
\end{figure}

\begin{proposition}[\lean{Lock.printed\_locks}]\label{prop:row}
Let $Q$ be even and $2\le s\le Q$. All homes record their true ends, size, direction and an arbitrary bit simultaneously. Each stage then applies the synchronous update of \texttt{Paper/Lock.lean} at least $s$ times. It applies the printed comparison to the target and its neighbour on the far side, with the stated direction and address tests. Start with the periodic arrangement above. For every sequence of bits there exists an infinite run. In every such run, at each recording every home has size $5Q-s$ and its two ends are never both complete.
\end{proposition}

The equivalence \lean{Lock.less\_iff} relates the comparison predicate to the transcription of the clauses on \pp{137}, with matching arm lengths. The agreement of this transcription with the printed instructions is a separate judgement.

\subsection{What this means for the printed argument}

Two steps in the proof of Lemma~21.11 need more than the text provides.
\begin{itemize}
\item The main step is the sentence quoted above. In the example each home always advances if it wants to, and no home ever becomes larger, whatever the coins are. So one needs a further reason why advancing should lead to growth, in order to bound the number of successful steps by $O(\log Q)$.
\item The bounds of tests which are chosen on the way are multiplied, according to the inequality (7.11). For this the bounds have to be fixed in advance (Section~\ref{sec:prices} and item~T3 in Appendix~\ref{app:departures}). In (21.18) a step that has turned out differently gets the impossible test, with the bound $0$, so there the bound depends on earlier outcomes.
\end{itemize}
The second point can be settled without changing the machine, by means of prices fixed in advance. For the first we found no argument with the printed comparison.

\subsection{The printed comparison in simulations}\label{sec:machine}

The example has equal homes in step with each other. Do such rows arise from a fresh start? We simulated one growth period on a ring, starting with germs of one cell, without noise, homes being treated as units. Two conventions of the printed rule were read in the way which is clearly intended (the end of Appendix~\ref{app:departures}). Figure~\ref{fig:scan} and Table~\ref{tab:fresh} show how often no home was ever full.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={font=\footnotesize}]
\draw[gray!25] (0,0)--(106,0); \node[left] at (0,0) {0\%};
\draw[gray!25] (0,8)--(106,8); \node[left] at (0,8) {1\%};
\draw[gray!25] (0,16)--(106,16); \node[left] at (0,16) {2\%};
\draw[gray!25] (0,24)--(106,24); \node[left] at (0,24) {3\%};
\draw[gray!25] (0,32)--(106,32); \node[left] at (0,32) {4\%};
\draw[gray!25] (0,40)--(106,40); \node[left] at (0,40) {5\%};
\draw[gray!25] (0,48)--(106,48); \node[left] at (0,48) {6\%};
\draw[->] (0,0)--(110,0); \draw[->] (0,0)--(0,52);
\draw (0.0,0)--(0.0,-1) node[below] {$1$};
\draw (22.0,0)--(22.0,-1) node[below] {$1.5$};
\draw (44.0,0)--(44.0,-1) node[below] {$2$};
\draw (66.0,0)--(66.0,-1) node[below] {$2.5$};
\draw (88.0,0)--(88.0,-1) node[below] {$3$};
\draw (105.6,0)--(105.6,-1) node[below] {$3.4$};
\node at (55,-9) {room on the ring, in full homes};
\draw[ink,thick] (0.00,0.00)--(8.80,0.00)--(17.60,0.28)--(22.00,1.12)--(26.40,19.56)--(30.80,35.32)--(33.00,38.56)--(35.20,23.44)--(39.60,2.92)--(41.80,0.00)--(44.00,0.00)--(52.80,0.00)--(66.00,0.00)--(88.00,0.00)--(105.60,0.00);
\draw[ink] (0.00,0.00)--(0.00,0.15); \node[circle,fill=ink,inner sep=1.1pt] at (0.00,0.00) {};
\draw[ink] (8.80,0.00)--(8.80,0.15); \node[circle,fill=ink,inner sep=1.1pt] at (8.80,0.00) {};
\draw[ink] (17.60,0.14)--(17.60,0.58); \node[circle,fill=ink,inner sep=1.1pt] at (17.60,0.28) {};
\draw[ink] (22.00,0.78)--(22.00,1.62); \node[circle,fill=ink,inner sep=1.1pt] at (22.00,1.12) {};
\draw[ink] (26.40,17.92)--(26.40,21.35); \node[circle,fill=ink,inner sep=1.1pt] at (26.40,19.56) {};
\draw[ink] (30.80,33.11)--(30.80,37.67); \node[circle,fill=ink,inner sep=1.1pt] at (30.80,35.32) {};
\draw[ink] (33.00,36.25)--(33.00,41.01); \node[circle,fill=ink,inner sep=1.1pt] at (33.00,38.56) {};
\draw[ink] (35.20,21.64)--(35.20,25.38); \node[circle,fill=ink,inner sep=1.1pt] at (35.20,23.44) {};
\draw[ink] (39.60,2.32)--(39.60,3.67); \node[circle,fill=ink,inner sep=1.1pt] at (39.60,2.92) {};
\draw[ink] (41.80,0.00)--(41.80,0.15); \node[circle,fill=ink,inner sep=1.1pt] at (41.80,0.00) {};
\draw[ink] (44.00,0.00)--(44.00,0.15); \node[circle,fill=ink,inner sep=1.1pt] at (44.00,0.00) {};
\draw[ink] (52.80,0.00)--(52.80,0.15); \node[circle,fill=ink,inner sep=1.1pt] at (52.80,0.00) {};
\draw[ink] (66.00,0.00)--(66.00,0.15); \node[circle,fill=ink,inner sep=1.1pt] at (66.00,0.00) {};
\draw[ink] (88.00,0.00)--(88.00,0.15); \node[circle,fill=ink,inner sep=1.1pt] at (88.00,0.00) {};
\draw[ink] (105.60,0.00)--(105.60,0.15); \node[circle,fill=ink,inner sep=1.1pt] at (105.60,0.00) {};
\node[circle,fill=ink,inner sep=1.3pt] at (80,46) {}; \node[right] at (81,46) {$Q=8$};
\draw[warm,thick] (0.00,0.00)--(8.80,0.00)--(17.60,0.00)--(22.00,0.40)--(26.40,6.40)--(30.80,12.72)--(33.00,17.76)--(35.20,20.08)--(39.60,6.96)--(41.80,0.48)--(44.00,0.00)--(52.80,0.00)--(66.00,0.00)--(88.00,0.00)--(105.60,0.00);
\draw[warm] (0.00,0.00)--(0.00,0.31); \node[diamond,fill=warm,inner sep=1.1pt] at (0.00,0.00) {};
\draw[warm] (8.80,0.00)--(8.80,0.31); \node[diamond,fill=warm,inner sep=1.1pt] at (8.80,0.00) {};
\draw[warm] (17.60,0.00)--(17.60,0.31); \node[diamond,fill=warm,inner sep=1.1pt] at (17.60,0.00) {};
\draw[warm] (22.00,0.17)--(22.00,0.94); \node[diamond,fill=warm,inner sep=1.1pt] at (22.00,0.40) {};
\draw[warm] (26.40,5.15)--(26.40,7.96); \node[diamond,fill=warm,inner sep=1.1pt] at (26.40,6.40) {};
\draw[warm] (30.80,10.90)--(30.80,14.84); \node[diamond,fill=warm,inner sep=1.1pt] at (30.80,12.72) {};
\draw[warm] (33.00,15.59)--(33.00,20.22); \node[diamond,fill=warm,inner sep=1.1pt] at (33.00,17.76) {};
\draw[warm] (35.20,17.77)--(35.20,22.68); \node[diamond,fill=warm,inner sep=1.1pt] at (35.20,20.08) {};
\draw[warm] (39.60,5.65)--(39.60,8.57); \node[diamond,fill=warm,inner sep=1.1pt] at (39.60,6.96) {};
\draw[warm] (41.80,0.22)--(41.80,1.05); \node[diamond,fill=warm,inner sep=1.1pt] at (41.80,0.48) {};
\draw[warm] (44.00,0.00)--(44.00,0.31); \node[diamond,fill=warm,inner sep=1.1pt] at (44.00,0.00) {};
\draw[warm] (52.80,0.00)--(52.80,0.31); \node[diamond,fill=warm,inner sep=1.1pt] at (52.80,0.00) {};
\draw[warm] (66.00,0.00)--(66.00,0.31); \node[diamond,fill=warm,inner sep=1.1pt] at (66.00,0.00) {};
\draw[warm] (88.00,0.00)--(88.00,0.31); \node[diamond,fill=warm,inner sep=1.1pt] at (88.00,0.00) {};
\draw[warm] (105.60,0.00)--(105.60,0.31); \node[diamond,fill=warm,inner sep=1.1pt] at (105.60,0.00) {};
\node[diamond,fill=warm,inner sep=1.3pt] at (80,41) {}; \node[right] at (81,41) {$Q=16$};
\draw[gray!70!black,thick] (0.00,0.00)--(8.80,0.00)--(17.60,0.40)--(22.00,1.60)--(26.40,11.20)--(30.80,20.00)--(33.00,28.40)--(35.20,25.20)--(39.60,7.40)--(41.80,2.20)--(44.00,0.00)--(52.80,0.00)--(66.00,0.00)--(88.00,0.00)--(105.60,0.00);
\draw[gray!70!black] (0.00,0.00)--(0.00,0.77); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (0.00,0.00) {};
\draw[gray!70!black] (8.80,0.00)--(8.80,0.77); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (8.80,0.00) {};
\draw[gray!70!black] (17.60,0.11)--(17.60,1.46); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (17.60,0.40) {};
\draw[gray!70!black] (22.00,0.81)--(22.00,3.15); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (22.00,1.60) {};
\draw[gray!70!black] (26.40,8.64)--(26.40,14.51); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (26.40,11.20) {};
\draw[gray!70!black] (30.80,16.48)--(30.80,24.25); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (30.80,20.00) {};
\draw[gray!70!black] (33.00,24.16)--(33.00,33.36); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (33.00,28.40) {};
\draw[gray!70!black] (35.20,21.22)--(35.20,29.90); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (35.20,25.20) {};
\draw[gray!70!black] (39.60,5.37)--(39.60,10.18); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (39.60,7.40) {};
\draw[gray!70!black] (41.80,1.23)--(41.80,3.93); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (41.80,2.20) {};
\draw[gray!70!black] (44.00,0.00)--(44.00,0.77); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (44.00,0.00) {};
\draw[gray!70!black] (52.80,0.00)--(52.80,0.77); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (52.80,0.00) {};
\draw[gray!70!black] (66.00,0.00)--(66.00,0.77); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (66.00,0.00) {};
\draw[gray!70!black] (88.00,0.00)--(88.00,0.77); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (88.00,0.00) {};
\draw[gray!70!black] (105.60,0.00)--(105.60,0.77); \node[rectangle,fill=gray!70!black,inner sep=1.1pt] at (105.60,0.00) {};
\node[rectangle,fill=gray!70!black,inner sep=1.3pt] at (80,36) {}; \node[right] at (81,36) {$Q=32$};
\end{tikzpicture}
\caption{How often no home was ever full during one growth period with the printed comparison, as a function of the room on the ring, that is, the ring size divided by $5Q$. Vertical bars are $95\%$ confidence intervals. With our comparison (Section~\ref{sec:rank}) a full home appeared in each of the same number of runs.}
\label{fig:scan}
\end{figure}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Room & $Q=8$ & $Q=16$ & $Q=32$\\
\midrule
1 & 0 & 0 & 0\\
1.2 & 0 & 0 & 0\\
1.4 & 0.04\% & 0 & 0.05\%\\
1.5 & 0.14\% & 0.05\% & 0.20\%\\
1.6 & 2.44\% & 0.80\% & 1.40\%\\
1.7 & 4.42\% & 1.59\% & 2.50\%\\
1.75 & 4.82\% & 2.22\% & 3.55\%\\
1.8 & 2.93\% & 2.51\% & 3.15\%\\
1.9 & 0.36\% & 0.87\% & 0.93\%\\
1.95 & 0 & 0.06\% & 0.28\%\\
2 & 0 & 0 & 0\\
2.2 & 0 & 0 & 0\\
2.5 & 0 & 0 & 0\\
3 & 0 & 0 & 0\\
3.4 & 0 & 0 & 0\\
5 & 0 & 0 & 0\\
10 & 0 & 0 & 0\\
\midrule
runs each & 20{,}000 & 10{,}000 & 4{,}000\\
\bottomrule
\end{tabular}

\par\medskip
\caption{The numbers behind Figure~\ref{fig:scan}. Each run has the length of $80$ stages of a home of size $5Q$. A zero in $20{,}000$, $10{,}000$ or $4{,}000$ runs means a frequency below $0.02\%$, $0.04\%$ or $0.1\%$ with confidence $95\%$. The program, the script with all parameters and seeds, and its output are \texttt{fresh.c}, \texttt{scan.py} and \texttt{scan.csv} in the folder \texttt{sim} of the source of this paper.}
\label{tab:fresh}
\end{table}

The effect needs a ring of a special size. It appears when there is not enough room for two full homes, but enough for two rivals of nearly full size, and is largest at a room of about $1.75$. At a room of $2$ or more we saw no such case. So this is an effect of small rings, and says nothing directly about the line. More time does not help: at a room of $1.7$ and with $Q=8$ the frequency was $4.35\%$, $4.42\%$ and $4.17\%$ after $20$, $80$ and $320$ stages. With our comparison the few exceptions were only late. In $100{,}000$ further runs of $20$ stages at this room there were two without a full home, and both had one when we let them run for $80$ stages. The effect is sensitive to the clocks. If the speed of every home varies at random by up to $2\%$ from stage to stage, the frequency at $Q=8$ and rooms of $1.7$ and $1.8$ falls to $2.80\%$ and $2.14\%$; with $10\%$ there were $3$ and $9$ cases in $20{,}000$ runs.

The program simplifies the machine. Homes are treated as units. In the runs with our comparison a full home always has priority, and the rule that a home which is larger by two ranks may take cells at any time (item~2 of Section~\ref{sec:rulechange}) is left out. These are observations, not theorems.

\emph{A new attempt in every period.} A home which is not full at the end of its growth period dissolves, and its cells begin again with new coins (\pp{134}). So a row of this kind lasts for at most one work period, and cannot by itself keep a colony from appearing later. The example does not refute Theorem~3.1 for the machine with the printed comparison. It concerns the length of time that is allowed for a colony to appear, on which the proof of Lemma~21.12 relies (item~G16 in Appendix~\ref{app:departures}). Whether that machine remembers its bit, with a weaker bound for the growth, is open. We expect that it does.

We met other obstacles of this kind when we worked out the printed argument in detail; they are listed with the changes in Section~\ref{sec:rulechange}. The common cause is that ``wins against'' is not an order. A home which loses a cell loses it to a home which need not be better in any fixed sense, so one cannot follow the winner and find something that has increased. The next section uses a comparison which is an order.

\section{Growth with a changed contest}\label{sec:growth}

We order priorities by pairs of integers and prove growth for the resulting contest. This section gives the rule, the statement and the idea of the proof. Appendix~\ref{app:growth} has the combinatorial part in full.

\subsection{Comparing the number of digits}\label{sec:rank}

The \emph{rank} $\rho$ of a home is the least integer $\rho\ge0$ with (shown size) ${}<4^{\rho}$, that is, the number of digits of the size in base~$4$. The comparison uses the following priority.
\begin{quote}
\emph{A home has priority over another if its rank is larger or if the ranks are equal and their respective bits are $1$ and $0$.}
\end{quote}
This comparison does not use completeness of an end. The other conditions for making and accepting an offer still apply. The pairs (rank, bit) are ordered lexicographically, and the winner is always strictly above the loser. In the row of Figure~\ref{fig:row} all ranks are equal, so the bits decide each contest, and a home with the bit $1$ between two with the bit $0$ gains on one side and loses nothing.

A positive recorded size of rank $\rho$ is at least $4^{\rho-1}$, and the corresponding stage has duration of order $4^\rho$ in the units used below. So a home which wins at both ends for a bounded number of stages has a larger rank. The factor $4$ gives enough room for this; compare the factor $\tfrac54$ in print.

The other changes in the growth rule are smaller, and are listed in Section~\ref{sec:rulechange}. They make sure that the shown size and the shown bit belong to a real home of nearly this size, not to a remnant.

\subsection{The statement}

Fix the constants of the machine, a message $s$, and a noisy history started from the homogeneous row $a_s$, with noise in the permitted range. Let $k\ge1$ be a level. Write $B_k$ for the width of its cells and $T^*_k$ for the longest time between two switches of such a cell, and put $B^*=B_{k+1}$, $T^*=T^*_{k+1}$. The \emph{start date} of level $k$ is
\[
   \mathcal T_1=0,\qquad \mathcal T_k=2264\,(T^*_2+\dots+T^*_k)\quad(k\ge2).
\]
Let $x\in\Z$. We say that a cell of level $k+1$ \emph{arrives} at $x$ if one is seen at some position $z$ with $x-78B^*<z<x+79B^*$ at some time $t$ with $\mathcal T_k\le t\le\mathcal T_k+2T^*$ (\lean{Lift21.arrived}). We ask for this under two conditions on the history.
\begin{enumerate}[label=(H\arabic*)]
\item \emph{No damage.} There is no damage of level $k$ at the places $y$ with $x-6792B^*\le y<x+6794B^*$ and the times $t$ with $\mathcal T_k-34T^*<t\le\mathcal T_k+2267T^*$.
\item \emph{The right colour, with one possible hole.} There is an interval $J$ of length at most $47551\,B_k$ and less than $\tfrac13B^*$ such that the following holds for each interval $[y,y+B_k)$ in the same window which does not meet $J$. A cell of level $k$ is seen at time $\mathcal T_k$ at a distance less than $3B_k$ from $y$. During the last $28\,T^*_k$ before $\mathcal T_k$ at least one cell of level $k$ was seen at a distance less than $B_k$ from $y$, and each such cell has the colour $s$. Those seen at the time $\mathcal T_k$ itself do not belong to a colony.
\end{enumerate}

\begin{theorem}[Growth; \lean{Race.blockGrowth}, \lean{Lift21.blocked\_cost}]\label{thm:growth}
For each level $k$ and each $x\in\Z$ there is an event $\mathcal E_k(x)$ with
\[
   \Pro(\mathcal E_k(x))\le e^{-(\kappa+1)(k+3)^2}
\]
such that, up to a set of histories of probability zero, in each history outside $\mathcal E_k(x)$ which satisfies \textup{(H1)} and \textup{(H2)} a cell of level $k+1$ arrives at $x$.
\end{theorem}

The event is more than an event of small probability. It is paid for by a budget of this price which reads only the window of (H1), so that it can be combined with others by Lemma~\ref{lem:budget}. The price is smaller than $\theta_k$ in \eqref{eq:sigma}, leaving room for the subsequent count. The hole $J$ is where the information about colours of the level below may have been lost, and the proof must handle it even when the window is clean. Spreading after arrival uses \lean{Lift21.advance}. The larger spatial margin is explained in item~10 of Section~\ref{sec:rulechange}.

\subsection{Following a home}\label{sec:follow}

A home may lose cells at any time to a stronger one, so it makes no sense to fix one home and watch it. Instead we follow the winner.

Measure distance in cells and time in units of $\tfrac18R\,T$, where $T$ is the longest time between two switches of a cell. The machine gives four facts about the stages of homes, which hold away from damage. Write $k=2\rho$, so that $2^k=4^\rho$ bounds the size. A stage $i$ has a site $x_i$ (the centre), an even number $k_i$, a bit, a starting time $s_i$ and an end $e_i$. Let $q=1200$.
\begin{enumerate}[label=(L\arabic*)]
\item The home extends at most $r_i\le2^{k_i}$ from its centre.
\item $2^{k_i}\le e_i-s_i\le q\,2^{k_i}$.
\item If the home has been cut by the time $t$ in its stage, then there is a stage $j$ of another home which was running at some time $u\le t$ with $u+2^{k_j}\le e_j$ and $s_i\le u+q2^{k_i}$, which touches the first one, $|x_i-x_j|\le r_i+r_j$, and which is stronger: either $k_i<k_j$, or $k_i=k_j$, $u>s_i$, and the bits are $0$ for $i$ and $1$ for $j$.
\item If the home is not cut in its stage, then a new stage of it begins at $e_i$, and its rank is not smaller.
\end{enumerate}

\begin{lemma}[Following, short form]\label{lem:follow}
Under the hypotheses and margins of Lemma~\ref{lem:followfull}, start from a stage of scale $k$ at time $s$ and choose a cap $K\ge k$. At a time $s\le t\le s+5q\,2^k$ in the window, either a present uncut stage of scale $k'\in[k,K]$ lies within $S\,2^{k'}$ of the reference site, or a stage above $K$ is recent at $t$ and lies within $S\,2^K$ plus its reach. Here $S=20q+8$.
\end{lemma}

A stage of scale $j$ is recent for $5q\,2^j$ time units from its start. It can have ended by the time we use this information. In the first alternative the distance is measured in the \emph{new} scale. Whenever we go to a larger rank the new scale is at least twice the old one, and pays for all the distance collected so far. Within one rank the bits prevent long chains: if $j$ has cut $i$ at the same rank, then $j$ has the bit $1$, and whoever cuts $j$ in the same stage has a larger rank.

The scale along the selected chain never decreases. An individual home can lose cells, and its bit may change in the next stage.

\subsection{One attempt}\label{sec:attempt}

Following alone allows the rank to stay constant. To force an increase we prescribe the outcomes of a bounded number of coin requests. For a round at rank $\rho$ put $b=4^\rho$ and measure time from the beginning of the round. The plan first looks for a rank-$\rho$ home in the allowed region. Near the selected centre it requests zeros, including at the preceding rank. At time $3201b$ it selects a rank-$\rho$ home nearby if one is present. Only at this selected centre and rank, and only from $3201b+b/2$ onwards, does it request ones. The round ends at $13602b$. The margins allow a choice of centre to be made before the coin it will use (\texttt{Race/Jobs.lean}).

In detail, let $z_0$ be a place and $\beta\ge0$, and let the round begin at the time $\sigma$. In this lemma distances are measured in cells of level $k$, times in the units of Section~\ref{sec:follow}, and a home $(i,z)$ \emph{stands} at a time if it has the scale $i$ and the centre $z$ and is present and uncut then. The \emph{first centre} $z_1$ is the centre of a home of rank $\rho$ which stands at $\sigma$ with $|z_1-z_0|\le\beta$. The \emph{second centre} $z_2$ is that of a home of rank $\rho$ which stands at $\sigma+3201b$ with $|z_2-z_1|\le24008b$ if there is one, and otherwise $z_2=z_1$. If there are several homes to choose from, a fixed rule decides. The requests concern the tosses made between $\sigma+b$ and $\sigma+13602b$ by homes of rank $\rho$ or $\rho-1$ with a centre within $24100b$ of $z_1$. A toss of rank $\rho$ at $z_2$ not earlier than $\sigma+3201b+b/2$ is requested to be $1$, and all the others are requested to be $0$.

\begin{lemma}[Attempt; \lean{Clean.works}]\label{lem:attempt}
Assume \textup{(H1)} and \textup{(H2)}, let $2\rho\le K$, and let $\sigma$ be not earlier than $8401\cdot2^K$ and the start date $\mathcal T_k$. Suppose that the round ends at least a time $12288\,Q\,T^*_k$ before some date $t^+\le\mathcal T_k+2T^*$, and that no cell of level $k+1$ has arrived at $x$. Let all places within $\beta+120040\cdot2^K$ of $z_0$ lie within $62$ colony widths of $x$, and let all homes with a centre within $\beta+24008\cdot2^K$ of $z_0$ have the colour $s$ until $t^+$. Suppose that a home $(2\rho,z)$ with $|z-z_0|\le\beta$ stands at $\sigma$. If every request is answered as prescribed, then one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item At the end of the round a home $(i',y)$ stands with $2\rho<i'\le K$ and $|y-z_1|\le96032\cdot2^{i'}$.
\item At some time during the round a stage $j$ with $k_j>K$ is recent and $|x_j-z_1|\le96032\cdot2^K+r_j$.
\end{enumerate}
\end{lemma}

\begin{proof}[Idea]
If a higher scale already appears, the following argument can use it. Otherwise, after the initial interval, competing stages of rank $\rho$ no longer carry a one. A selected home is then protected against a cut, and its subsequent ones allow it to gain cells at the shorter side. The argument on the machine bounds the delays for each gain. At the low ranks where this estimate is used, a home cannot already be full. It must reach size at least $4^\rho$ within the allotted number of stages.
\end{proof}

The bound $M$ on the number of requests is independent of the rank and of the level. It uses both the time between successive stages and the space a home occupies. Write $1-p_0$ for the resulting upper bound on the price of a failed attempt (Appendix~\ref{app:growth}). This is a bound for the prescribed observations, including the adaptively chosen centre.

\subsection{The climb}\label{sec:climb}

An attempt at rank $\rho$ costs a time of $13602\cdot4^\rho$ units, and the scales form a geometric series. So we can make many attempts at the small ranks at almost no cost in time. Let $\rho_{\max}$ be the highest rank, that of a full home. In one \emph{block} of time we make $C(j+1)$ attempts in a row at the rank $\rho_{\max}-J-j$, for $j=\rho_{\max}-J,\dots,1,0$, that is, with increasing rank (Figure~\ref{fig:block}); $C$ and $J$ are absolute numbers.

\begin{lemma}[Climb; \lean{Ascent.Facts.climb}]\label{lem:climb}
Given the initial home, time and distance hypotheses of Lemma~\ref{lem:climbfull}, a good round at each scale through the cap suffices to find a recent stage above the cap during the climb. The distance bound there depends on the elapsed time and the scale.
\end{lemma}

Between two won attempts we follow the home by Lemma~\ref{lem:follow}, and the distance is controlled by the elapsed time: the homes which count move by at most a constant times (elapsed time $+$ own size). The probability that all attempts at the rank $\rho_{\max}-J-j$ fail is at most $(1-p_0)^{C(j+1)}$. The sum over $j$ is a geometric series, and is small if $C$ is large, \emph{no matter how many ranks there are}. This is the reason why the cost does not depend on the level.

\subsection{The finish}\label{sec:finish}

At the top a bounded number of ranks remain. A home which spans a colony or more takes a large part of the window for itself, and we must see to it that the final home comes to its full size $5Q$. In print this is again a matter of single steps. We make one bet for the whole finish:
\begin{itemize}
\item one attempt at each rank strictly above $\rho_{\max}-J$ through $\rho_{\max}-24$;
\item then all homes of the last $24$ ranks near the place toss $0$, except for one \emph{champion} at each rank in turn, which is selected at a fixed date when its rank comes up and tosses $1$ for a fixed number of stages.
\end{itemize}
If the bet is won, the champion gains a digit in each round, at a distance of at most $17$ colony widths, and in the end it is full. A full home which nobody can cut keeps its cells to the end of its work and makes colonies (\lean{Spot.no\_block}).

The finish has a bounded number $F$ of coins, so it is won with a probability at least $e_F>0$, again independent of the level.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm]
 \draw[->] (0,0)--(126,0) node[right,font=\footnotesize]{time};
 \draw[->] (0,0)--(0,58) node[above,font=\footnotesize]{rank};
 \foreach \x/\y/\w/\n in {0/4/0.5/8, 4/8/0.8/7, 9.6/12/1.2/6, 16.8/16/1.8/5, 25.8/20/2.8/4}
  {\foreach \i in {1,...,\n} {\draw[fill=soft] (\x+\w*\i-\w,\y) rectangle (\x+\w*\i,\y+3);}}
 \foreach \x/\y/\w in {37/25/3.5, 40.5/29/4.5, 45/33/6} {\draw[fill=softwarm] (\x,\y) rectangle (\x+\w,\y+3);}
 \foreach \x/\y in {55/38,77/43,99/48} {\draw[fill=warm!60] (\x,\y) rectangle (\x+20,\y+3);}
 \draw[dashed,gray] (37,0)--(37,54) (52,0)--(52,54);
 \node[font=\footnotesize] at (18,-4) {many attempts per rank};
 \node[font=\footnotesize,align=center] at (44.5,-6) {one attempt\\ per rank};
 \node[font=\footnotesize] at (86,-4) {one champion per rank};
 \draw[decorate,decoration={brace,amplitude=4pt}] (0,55.5)--(37,55.5) node[midway,above=4pt,font=\footnotesize]{climb};
 \draw[decorate,decoration={brace,amplitude=4pt}] (37.6,55.5)--(119,55.5) node[midway,above=4pt,font=\footnotesize]{finish};
\end{tikzpicture}
\caption{One block (schematic). Lower ranks get more attempts; their time is negligible, because the time of an attempt grows by the factor $4$ from rank to rank. In the climb one success for each rank is enough. The finish must succeed at once.}
\label{fig:block}
\end{figure}

\subsection{Counting}\label{sec:count}

The price of a block, a bound for the probability that it fails, is the price of the climb plus that of the finish:
\begin{equation}\label{eq:block}
 (1-e_F)+\sum_{j\ge0}(1-p_0)^{C(j+1)}\;\le\;1-\tfrac12e_F ,
\end{equation}
if $C$ is large, given $F$. The block fits into a time of a constant times $RTQ$. The period of the next level contains at least a constant times $a^{k+1}$ such blocks, one after the other. The bets in different blocks concern different coins, and each bet is made by looking at the past only. So by Lemma~\ref{lem:budget} the price that all blocks fail is at most
\[
  (1-\tfrac12e_F)^{\,\text{const}\cdot a^{k+1}}\;\le\;e^{-(\kappa+1)(k+3)^2}\le\theta_k
\]
since $a^2$ was chosen large compared to $\kappa$, and Theorem~\ref{thm:growth} follows. 

The constants in this argument are $M=2^{49}$, $F=2^{140}$, $J=2^{50}$, and $C=4(F+4)4^M$. We made no attempt to make them small. What matters is that they do not depend on the level, so that $a$ and $R$ can be chosen afterwards; these are much larger (Appendix~\ref{app:constants}).

\begin{remark}
\Gacs\ counts single stalling steps of a home and allows for a step at each of the $O(\log Q)$ sizes. We count blocks, each of which goes through all sizes. The price per block is bounded away from $1$ because low ranks can be tried more often. This replaces the sum (21.17) over subsets of steps.
\end{remark}

\section{Finite space}\label{sec:rings}

\subsection{The role of the time}

In Theorem~3.1 \Gacs\ says about a space of size $N$ that in any cell ``at time $t$, the probability of forgetting it at time $t$ is bounded by $\eps^{h_0(N,c_2)}$'' (\pp{21}). Elsewhere in the text it is clear that the time enters as a factor: on \pp{20} \Gacs\ observes that a noisy finite system eventually forgets its start, and the proof on \pp{220} ends with a term proportional to $t_1\eps^{h_0(N,c)}$. We first show that this factor cannot be left out.

\begin{proposition}[\lean{printedRing\_needs\_time}]\label{prop:printed}
Let $P$ be any transition matrix on $\{0,1\}^q$ and $F$ a field. There are no constants $C$, $\delta>0$, $c_2>1$, $N_0$ and no states $a_s$ with $\rd_F(a_s)=s$ such that for every message $s$, all $0<\eps\le\delta$, all $N\ge N_0$, every matrix $Q$ with \eqref{eq:near}, and the trajectory $\eta$ of $Q$ on $\Z_N$ started from $a_s$,
\[
 \Pro\bigl(\rd_F(\eta(x,n))\ne s\bigr)\le C\,\eps^{h_0(N,c_2)}\qquad\text{for all }x\in\Z_N,\ n\ge1 .
\]
\end{proposition}

\begin{proof}
Fix $N\ge\max(N_0,2)$ and two distinct messages $s,s'$. Take $0<\eps<1$ small enough that $\eps\le\delta$ and $C\eps^{h_0(N,c_2)}<1/2$, and use the positive perturbation $Q$ from the proof of Corollary~C. Its transition kernel on the finite set of rows has strictly positive entries. The row distributions from the two starts therefore approach one another. But the proposed estimate keeps their probabilities of reading $s$ at site $0$ apart by at least $1-2C\eps^{h_0(N,c_2)}>0$ for every $n\ge1$.
\end{proof}

The distinction between a rate and a probability at a specified date matters here. On \pp{21} \Gacs\ describes a finite time scale, and Theorem~3.3 contains a time factor. So we read the sentence as a time-dependent estimate, and this is Theorem~B. Proposition~\ref{prop:printed} leaves open the optimal dependence on time.

\subsection{The other terms}

The terms $n^{-c}$ and $C\eps$ already occur on the line. A further term $CN^{-c}$ pays for possible failure to organize the whole ring by the chosen date. On \pp{219} the printed argument estimates $\Pro(\neg\mathcal B)$ by $Q_n^*\sigma_n$, and this term has to be added to the final estimate on \pp{220}. For fixed $N$, our upper bound on this contribution does not depend on $\eps$. At a fixed time the error nevertheless tends to zero with the noise, by a direct estimate which holds for the same matrix on every ring, large or small:
\begin{equation}\label{eq:earlyring}
 \Pro\bigl(\rd_F(\eta(x,n))\ne s\bigr)\le\min(n^2,\,nN)\,\eps\qquad\text{for all }x\in\Z_N,\ n\ge0
\end{equation}
(\lean{early\_ring}). The proof is that of Lemma~\ref{lem:cone}; there are only $nN$ places at which an error can have occurred before the time $n$. For times between, when $n^2\eps$ is no longer small, only the term $CN^{-c}$ is available. Whether an improved argument can reduce it is open.

Equation~\eqref{eq:horizon} controls the probability of a wrong reading at each specified site and date. Bounding the probability of even one error somewhere during the entire interval would require a different estimate. At $n$ of order $\eps^{-h_0(N,c_2)}$ the last term in \eqref{eq:B} can already be of constant order.

For comparison, an elementary coupling gives an upper bound on any guarantee uniform over perturbations. Run the two copies with the same randomness. At each step refresh each site independently with probability $\eps$ from the uniform law, using the same refreshes for both copies. Otherwise use $P$. After the first simultaneous refresh of all $N$ sites, the two copies agree for ever. Thus the difference in their probabilities for any event on the row at time $n$ is at most $(1-\eps^N)^n$. An error bound $\delta'<1/2$ for two distinct messages would require $1-2\delta'\le(1-\eps^N)^n$. At fixed $\delta'$ this gives an upper time scale $O(\eps^{-N})$ for this perturbation. This quantitative comparison is a calculation by hand.

\subsection{Proof of Theorem B}

Unroll a noisy history on the ring by putting $\tilde\eta(x,n)=\eta(x\bmod N,n)$ on the line. Each site sees the correct neighbours. However, sites separated by $N$ have identical states. In general the unrolled law need not satisfy \eqref{eq:noisy} for tests on the whole line.

\begin{lemma}[\lean{Seven.Ring.price}]\label{lem:narrow}
Let $D$ be a measurable event on line histories paid for by a budget of price $p$ with support in $[a,a+N)\times\N$. Then $\Pro(\tilde\eta\in D)\le p$.
\end{lemma}

\begin{proof}
At each date reduction modulo $N$ is injective on the sites that the next budget value reads. A rectangle test on those sites therefore has the same bound as on the line. As in the proof of Lemma~\ref{lem:budget}, one can extend this marginal by the unperturbed law elsewhere to estimate the next budget value. Iteration gives the result. When payment holds only up to exceptional histories, the exceptional set must be null for the unrolled ring law (\lean{Seven.Ring.price\_ae}).
\end{proof}

\emph{The last level.} Keep the convention $k=1,2,\ldots$ for levels, so level $k$ has Lean index $k-1$. Let $B_k$ be its cell width and $W=3C_1$. Choose $K$ maximal with $WB_K\le N$. For times at which the line proof uses a level at most $K$, the needed strips fit and the same argument yields \eqref{eq:A}.

\emph{Later times.} Translation of the underlying row commutes with observation (\lean{RingShift.see\_repeats}). Hence at most $N$ strip positions suffice at level $K$. By a union bound the probability of a failed strip at the organization date is at most
\[
       N\sigma_K\le N^{-c}
       \qquad\text{(\lean{RingEnd.start\_term}).}
\]
In fact $N<WB_{K+1}$ gives $2\log N\le(K+2)^2\log R$. When all these strips succeed, the whole level has the right colour. The persistence argument (\lean{RingEnd.stays}) then requires absence of damage only in the specified space-time window of that level.

Two choices of an auxiliary parameter separate local errors from this last damage event. The estimates allow a multiplier $0<r\le1$ with $\eps\le r\alpha^2$. To pay for local errors on descent, fix $\alpha=\alpha_0$ at the permitted threshold and take $r=\eps/\alpha_0^2$. This retains the factor proportional to $\eps$. For damage at the last level, take $\alpha=\sqrt\eps$ and $r=1$. The bound for the whole window is a constant times
\begin{equation}\label{eq:ringdamage}
    n\,(Q_K U_K)^2 E_K(\sqrt\eps).
\end{equation}
The bound \eqref{eq:error} is not sharp enough here, since it leaves a power of $4$ which grows with $K$. We include the factors which grow with the level in the quantity that is squared. Put
\[
   G_k(\alpha)=676^2R^{15}\,(R\,Q_kU_k)^5\,E_k(\alpha).
\]
\begin{lemma}[\lean{Eleven.squares}, \lean{Eleven.iterated}]\label{lem:normal}
$G_{k+1}(\alpha)\le G_k(\alpha)^2$, and hence $G_k(\alpha)\le G_1(\alpha)^{2^{k-1}}$ for $k\ge1$.
\end{lemma}
\begin{proof}
Write $w_k=RQ_kU_k$. The schedule satisfies $w_{k+1}\le R^3w_k$ (\lean{Eleven.area\_next}), so by \eqref{eq:square}
\[
 G_{k+1}\le676^2R^{15}\cdot R^{15}w_k^5\cdot676^2\,(Q_kU_kE_k)^2
   \le\bigl(676^2R^{15}\bigr)^2w_k^{10}E_k^2=G_k^2,
\]
since $(Q_kU_k)^2\le w_k^2\le w_k^5$.
\end{proof}
Clearly $(Q_kU_k)^2E_k\le G_k$. For $\alpha=\sqrt\eps$ we have $G_1(\sqrt\eps)=g\,\sqrt\eps$, where $g=4\cdot676^2R^{15}(RQ_1U_1)^5$ depends on $R$ only. If $\eps\le g^{-4}$, then $G_1(\sqrt\eps)\le\eps^{1/4}$. Therefore, for all large $N$,
\[
   (Q_K U_K)^2 E_K(\sqrt\eps)
       \le \eps^{\,2^{K-1}/4} \le \eps^{\,h_0(N,c_2)}
       \qquad\text{(\lean{RingEnd.noise\_term}).}
\]
For the second inequality take $c_2=2^{1/(2\sqrt{\log R})}$. The bound on $\log N$ above implies $\log_2 h_0(N,c_2)\le (K+2)/2\le K-3$ for $K\ge8$. Combining the start, damage and descent estimates gives \eqref{eq:B} with a common enlarged constant.\qed

The argument uses the same machine on the line and on all sufficiently large rings.

\section{Continuous time and early times}\label{sec:continuous}

This section explains the proofs of Theorems~D and~E. The next six subsections and the first half of the seventh are about Theorem~D. The machine is, up to details, the one which \Gacs\ uses for this purpose (Theorem~7.3, pp.~72--74). The last part of the argument is new. The names of declarations refer to the folders \texttt{Cont32}, \texttt{Strong32} and \texttt{Power32} of the release, and for the last part to \texttt{Paper/Cone.lean}, \texttt{Paper/ConeRates.lean} and \texttt{Paper/SmallNoise.lean}.

\subsection{The machine}

Let $\Tr$ be the rule of the discrete machine. It is arranged so that the letter of a cell changes at every step. Fix a large number $N=2^m$. A cell of the new machine has the state
\[
   (i;\;b;\;b_-,b_+),\qquad 0\le i<N .
\]
Here $i$ is the position of a \emph{clock hand}, $b$ is the letter which the cell \emph{shows}, and $b_-,b_+$ are copies of letters shown by its neighbours. The hand moves on by one at the rate $N$, from $N-1$ back to $0$. The move from $0$ to $1$ also replaces the copies by the letters which the neighbours show at this moment. The move from $N-1$ to $0$ also replaces $b$ by $\Tr(b_-,b,b_+)$, with a fair coin where $\Tr$ asks for one. All other rates are zero (\lean{Machine.go}, \lean{Machine.rates}). The field is the colour of $b$, and the start with the message $s$ is $(0;a_s;a_s,a_s)$ in every cell.

So a cell shows each letter for $N$ moves of its hand, which take about one unit of time. A jump whose rate in $R$ is zero is called \emph{illegal}. In a perturbed matrix illegal jumps have rates below $\eps$, and the total rate of the illegal jumps of a cell is below $|S|\eps$.

\subsection{The discrete proof on another ground}

By the definition of the process it suffices to prove the bound for the time-sliced automata, uniformly for all small time steps. In such an automaton the cells do not work in step. As long as the clocks keep to their limits, a cell shows each letter for a time between two bounds $T_*$ and $T^*$, with $T^*/T_*\le1+5\cdot10^{-7}$, and it takes its copies soon after it has begun to show a new letter.

The proof of Theorem~A can live with this. Above the lowest level it always had to, since the work periods of colonies vary. We therefore collected what the proof uses about the lowest level in one structure, the \emph{ground} (\lean{Cont32.Ground}), and proved that the machine just described provides one, provided that a clock error or an illegal jump is counted as an error of the cell. Growth and the other parts of the proof of Theorem~A were then carried over to every ground (\lean{growth\_on\_all\_grounds}). Most of this was done by a program written in Lean, which repeats the definitions and proofs with the ground as an additional parameter. The program need not be trusted, because the kernel checks every declaration it produces.

\subsection{Why this is not enough}

Let $X$ bound the probability that in a given period the clock of a cell does not keep to its limits, or an illegal jump occurs in the cell. By making $N$ large and then $\eps$ small one gets $X$ as small as one likes. But for a fixed $N$ the clock errors have a positive probability which does not depend on $\eps$. If they count as errors, the discrete theorem gives only the bound
\[
   f(t)+C\,(X+\eps),
\]
and the second term does not tend to zero with $\eps$. In this way one obtains for each tolerance a matrix which respects it. The printed proof has the same form: on \pp{73} the number of clock positions is chosen depending on the error $\eps$ of the simulated medium, and Theorem~3.2 is then deduced in Corollary~7.21. The definitions, however, ask for one matrix and an error $f(t)+O(\eps)$ for all small $\eps$ (Definitions~3.1 and~2.20). This is what Theorem~D says, and it needs a further argument.

\subsection{A late cell does not lie}

A cell whose clock is slow or fast still computes with the letters it has copied, by the rule. For the message only one property of the rule matters: the colour of the new letter is always the colour of the cell itself or of one of its two neighbours (\lean{chip\_passes}). Hence clock errors alone cannot create a wrong colour. They can only help an existing one to spread.

\begin{lemma}[\lean{Strong32.traced}]\label{lem:trace}
Consider a history of the time-sliced automaton with the start $(0;a_s;a_s,a_s)$ in every cell, and suppose that the cell $x$ has a wrong colour, in the letter it shows or in one of its copies, after $n$ steps. Then there is a path backwards in time from $(x,n)$, moving by at most one cell in each step, such that every cell on it has a wrong colour in the same sense at that time, and the path ends at an illegal jump.
\end{lemma}

\begin{proof}
Consider the last step. If the cell already had a wrong colour before it, we stay at this cell. Otherwise the cell made a move, and we assume that the move was legal. The cell did not get the wrong colour by applying the rule to its own letters, by the property just mentioned. So the move was the one from $0$ to $1$, and one of the neighbours showed a wrong colour. In both cases we find a wrong colour one step earlier at a distance of at most one. At the start there is no wrong colour, so before we get there we must meet an illegal jump.
\end{proof}

An illegal jump has a price proportional to $\eps$. This is not yet a proof, since the path can be as long as the history, and somewhere on such a long path there will be an illegal jump. The hierarchy must confine the path.

\subsection{Trees of damage}

A \emph{tile} is a pair of a cell and an interval of time, one period long. It is \emph{dirty} if the clock of the cell does not keep to its limits in a test which starts in this interval, or if an illegal jump occurs in the cell during the interval. Such a test can reach into the following interval. So the price $X$ of a dirty tile is paid by the updates of this cell in two successive intervals (\lean{leaf\_paid}).

Let $g_0<g_1<\dots$ be distances which grow like those between the levels of the hierarchy. A \emph{tree of rank $0$} is a dirty tile. A \emph{tree of rank $j+1$} consists of two trees of rank $j$, with roots at a distance of at most $g_j$, such that no tile of the one is equal or adjacent in time to a tile of the other at the same cell. A tree of rank $j$ has $2^j$ dirty tiles. The updates which pay for them lie in disjoint regions, and so the product rule of Section~\ref{sec:prices} bounds the probability that a specified tree of rank $j$ occurs by $X^{2^j}$ (\lean{tree\_cost}). No independence of the tiles is claimed or needed. There is a number $H$, which depends on the discrete machine but not on $N$, such that the number of possible trees of rank $j$, multiplied by the number of all the positions over which we shall have to sum, is at most $H^{21\cdot2^j}$ (\lean{funded\_ladder}).

The trees enter through the proof of Theorem~A. Consider the place $x$ at a time at which at least $K$ periods have passed, and a box around it with sides proportional to $K$. The recursion of Section~\ref{sec:prices} was a recursion for probabilities. Carried out for a single history, it says the following. Let the letters shown in the box be inspected at certain check times, $M+4$ of them in each period, where $M$ is a number that depends only on the discrete machine. Here we use the discrete machine for the exponent $\kappa=c+3$. Outside an event of probability at most $(M+4)K^2(K/2)^{-\kappa}$, every wrong colour shown at a check time in the box lies near an island of damage of some level $j$, and hence near a tree of rank $j$, at a distance of at most some $r_j$ (\lean{Strong32.explained}). The exceptional event pays, among other things, for the coins used in the growth of the first colonies.

\subsection{Following the wrong colour}

Suppose that $x$ shows a wrong colour after at least $K$ periods, outside the exceptional event. Follow the path of Lemma~\ref{lem:trace}. While it is in the box, each of its points lies near a tree. This needs a remark, since at a point of the path the wrong colour may be only in a stored copy, or the time may lie between two check times. But then there is, within a distance of five tiles, either a dirty tile or a wrong colour shown at a check time (\lean{Strong32.uncovered}). A dirty tile is a tree of rank $0$. In the other case there is a tree near the wrong colour that is shown, and it is near the point of the path as well. If it travels far from $x$, then the trees which cover its different parts can be combined, and give a tree of higher rank: there are distances $\rho_0<\rho_1<\dots$ such that a covered path which gets further away than $\rho_J$ yields a tree of rank at least $J$ near $x$ (\lean{Strong32.confined}). So we have one of two cases (\lean{Strong32.paid}).
\begin{enumerate}[label=(\alph*)]
\item There is a tree of rank at least $J$ near $x$.
\item For some $j$ there are a tree of rank $j$ near $x$ and an illegal jump within a distance of about $\rho_{j+1}$.
\end{enumerate}
In case (b) the illegal jump may belong to one of the tiles of the tree, so we keep the price of all tiles but one. Summing over all trees and places we obtain
\begin{equation}\label{eq:trees}
  \sum_{j\ge J}\bigl(H^{21}X\bigr)^{2^j}
  \;+\;2|S|\eps\,\sum_{j\ge0}H^{21\cdot2^j}X^{2^j-1}
  \;\le\;2\cdot2^{-2^J}+4H^{21}|S|\,\eps,
  \qquad\text{if } H^{21}X\le\tfrac12
\end{equation}
(\lean{Strong32.bad\_cost\_sharp}). Now the order of the choices is the right one. The number $H$ comes from the discrete machine. Then $N$ is chosen such that $H^{21}X\le\frac12$, and with it the matrix $R$, once and for all. Then come the constants $C$ and $\delta$, and only then $\eps$ (\lean{Strong32.tuned}). In the part of the error that is proportional to $\eps$ the probability $X$ of a clock error appears only in a convergent series.

For $J$ we take the largest rank for which $\rho_J$ fits into the box. In terms of the time $t$ we can take $K=\lfloor t/2\rfloor-2$, and $J$ tends to infinity with $t$. Then the bound is $f(t)+4H^{21}|S|\,\eps$ with
\[
   f(t)=2\cdot2^{-2^J}+(M+4)\,K^2\,(K/2)^{-\kappa},
\]
and this function depends neither on $\eps$ nor on the time step (\lean{Strong32.slice\_sharp}). The second term is of the order $K^{-c-1}$, hence smaller than $t^{-c}$ for large $t$. So is the first. The distances grow like $\rho_J\le E^{(J+1)^2}$ with a constant $E$, so $\log K$ is at most a constant times $(J+2)^2$ (\lean{Strong32.rank\_room}), and $2^J$ exceeds every multiple of this when $J$ is large. Hence there is a time $T$ which depends only on $R$ and $c$ such that $f(t)\le t^{-c}$ for $t\ge T$ (\lean{Strong32.decay\_power}). Letting the time step tend to zero we get \eqref{eq:D} for the process itself and $t\ge T$. The times before $T$ are left.

\subsection{Early times}\label{sec:early}

For early times the hierarchy is not needed. Let $V$ be the set of states which have the colour of the message, in continuous time both in the letter shown and in the two copies. A cell whose context lies in $V^3$ does not leave $V$ by the rule. This is the property of the colour used in Lemma~\ref{lem:trace}, and it holds for the discrete machine as well (\lean{one\_matrix\_keeps}). So a cell outside $V$ needs an error in its past.

\begin{lemma}[\lean{Memory.cone}]\label{lem:cone}
Let $\eta$ be a noisy history at level $\eps$ of the matrix of Theorem~A, started from $a_s$. Then the colour of $\eta(x,n)$ is wrong with probability at most $n^2\eps$, for all $x$ and $n$.
\end{lemma}

\begin{proof}
If the colour is wrong at $(x,n)$ with $n\ge1$, then either it was right in the whole context at the time $n-1$, and an error has occurred, or it was wrong at one of the three cells of the context. In the second case we repeat the argument. At the time $0$ all colours are right, so we find a $k<n$ and a cell $y$ with $|y-x|\le k$ such that the context of $y$ was right at the time $n-1-k$ and the colour of $y$ was wrong one step later. For given $k$ and $y$ this has probability at most $\eps$ by \eqref{eq:noisy}, since $P$ gives it the probability $0$. The number of pairs is $\sum_{k<n}(2k+1)=n^2$.
\end{proof}

In continuous time a wrong state can cross many cells in a short time, but this is improbable. Let $\varrho$ be an upper bound for the total rate of the jumps of a cell, in every context and for every perturbation considered.

\begin{lemma}[\lean{Memory.early}, \lean{Memory.slowly}]\label{lem:slow}
Let $\eta$ be a process whose rates are an $\eps$-perturbation of $R$, started from $a_s$. Then for all $x$, $t$ and every integer $L\ge0$
\[
 \Pro\bigl(\eta(x,t)\notin V\bigr)\le|S|\,e^{(2\varrho+1)t}\,\eps
 \qquad\text{and}\qquad
 \Pro\bigl(\eta(x,t)\notin V\bigr)\le(2L+1)\,t\,|S|\,\eps+e^{8\varrho t-L}.
\]
\end{lemma}

\begin{proof}
It is enough to prove both for the sliced automata, with $t=n\delta$. Let $p_n$ be the largest probability of a cell to be outside $V$ after $n$ steps. In one step a cell in $V$ leaves $V$ by an illegal jump, with probability at most $\delta|S|\eps$, or it jumps while one of its neighbours is outside $V$. So $p_{n+1}\le(1+2\varrho\delta)p_n+\delta|S|\eps$, and the first bound follows by induction.

For the second bound consider the $2L+1$ cells at a distance of at most $L$ from $x$. An illegal jump occurs in one of them within $n$ steps with probability at most $(2L+1)\,n\delta\,|S|\eps$. Suppose that there is none, and that $x$ is outside $V$ at the end. Then the wrong colour has come from outside. Call every cell at a distance of more than $L$ from $x$ \emph{reached}, from the start. Any other cell becomes reached when it jumps while one of its neighbours is reached. By induction over the time a cell outside $V$ is reached, hence so is $x$. For the probability $r_n(y)$ that $y$ is reached after $n$ steps we have $r_{n+1}(y)\le r_n(y)+\varrho\delta\,(r_n(y-1)+r_n(y+1))$, and by induction
\[
   r_n(y)\le e^{|y-x|-L+8\varrho n\delta},
\]
since $1+2e\varrho\delta\le e^{8\varrho\delta}$. For $y=x$ this is the second term.
\end{proof}

\begin{proof}[End of the proof of Theorem D]
For $0<t<T$ the first bound of Lemma~\ref{lem:slow} is at most $C'\eps$ with $C'=|S|e^{(2\varrho+1)T}$. Here $T$ and $\varrho$ do not depend on $\eps$. So \eqref{eq:D} holds for all $t>0$, with a larger constant (\lean{memory\_rates}).
\end{proof}

\begin{proof}[Proof of Theorem E]
Given $\beta<1$ choose $c>1$ with $\theta=c/(c+2)>\beta$, and take the rules of Theorems~A and~D for this $c$. Let $T_\eps=\eps^{-1/(c+2)}$. This is the time at which the two estimates meet:
\[
    T_\eps^2\,\eps=T_\eps^{-c}=\eps^{\theta}.
\]
In discrete time the error is at most $n^2\eps\le\eps^\theta$ for $n\le T_\eps$ by Lemma~\ref{lem:cone}, and at most $n^{-c}+C\eps\le\eps^\theta+C\eps$ for $n>T_\eps$ by Theorem~A. So it is at most $(1+C)\eps^\theta$ at all times, and this is at most $\eps^\beta$ if $\eps$ is small enough. For a matrix $Q$ satisfying \eqref{eq:near} use this with the level $2^q\eps$. The constant factor $2^{q\theta}$ which this brings is again absorbed for small $\eps$, since $\theta>\beta$.

In continuous time let $L=\lceil(8\varrho+1)T_\eps\rceil$. For $t\le T_\eps$ the second bound of Lemma~\ref{lem:slow} is at most a constant times $T_\eps^2\eps=\eps^\theta$, plus $e^{-T_\eps}$, which is at most a constant times $T_\eps^{-c}=\eps^\theta$. For $t>T_\eps$ use Theorem~D.
\end{proof}

On rings Lemma~\ref{lem:cone} remains true, with $nN$ in place of $n^2$ where this is smaller. This is \eqref{eq:earlyring}.

\subsection{What the proof does not give}

For continuous time we have no version of the late bound on finite rings. We also did not prove Theorem~7.4, the analogue of Theorem~3.1 for general media with variable periods, from which \Gacs\ derives Theorem~3.2; our proof concerns only the machine described above.

\section{The formal proof}\label{sec:formal}

\subsection{What is checked}

The proof is written in Lean~4~\cite{Lean4} on top of the library Mathlib~\cite{Mathlib}. The release contains \numModules\ files with about \numLines\ lines, not counting Mathlib. Table~\ref{tab:files} shows the entry points. The release specifies nineteen checks in \texttt{Paper.lean}, including Theorems~A, B, D and~E, Corollary~C, the bound \eqref{eq:horizon} and the propositions on the germs of one cell, the repeating row, the frozen row and the printed ring estimate. Each compares the output of \lstinline|#print axioms| with the expected three axioms of Lean (propositional extensionality, classical choice and soundness of quotients). An added axiom or a proof gap carried by one of these declarations changes its reported dependencies and fails the check. The file \texttt{Paper/Examples.lean} contains further checks.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}L{0.32\textwidth}L{0.62\textwidth}@{}}
\toprule
File & Content\\
\midrule
\texttt{Paper/Statements.lean} & all definitions needed for Theorems A, B and E(a), and the three statements; imports Mathlib only\\
\texttt{Paper/Results.lean} & Theorems A and B; Corollary C; existence of noisy histories; on finite space a bound without the time is impossible\\
\texttt{Paper/Continuous\allowbreak Statement.lean} & the further definitions needed for Theorems~D and~E(b), and the two statements; imports the first file and Mathlib only\\
\texttt{Paper/SmallNoise.lean} & Theorems~D and~E; the early bound on rings\\
\texttt{Paper/Cone.lean}, \texttt{Paper/ConeRates.lean} & Lemmas~\ref{lem:cone} and~\ref{lem:slow}\\
\texttt{Paper/Continuous.lean} & existence and uniqueness of the process\\
\texttt{Paper/Noise.lean} & deterministic noise with the stated filtration, hidden information and the ring horizon\\
\texttt{Paper/Lock.lean}, \texttt{Paper/LockRules.lean} & the repeating row of Section~\ref{sec:obstruction}\\
\texttt{Paper/Examples.lean} & the examples listed in Appendix~\ref{app:departures}\\
\texttt{Paper/PrintedRing.lean} & the proof behind Proposition~\ref{prop:printed}\\
\texttt{Race/} & growth: Section~\ref{sec:growth} and Appendix~\ref{app:growth}\\
\texttt{Ring\emph{\ldots}.lean}, \texttt{Race33/} & finite space: Section~\ref{sec:rings}\\
\texttt{Cont32/}, \texttt{Strong32/}, \texttt{Power32/} & continuous time: Section~\ref{sec:continuous}\\
\texttt{Gacs/Paper/S\emph{nn}/} & the sections of \cite{Gacs2001}, by number\\
other folders & parts of the proof that a colony simulates a cell\\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{Where to find things in the release.}\label{tab:files}
\end{table}

\subsection{What the size means}

The formal proof is very long compared to the paper, which has about 230 pages. Much of the work concerns \S\S14--20: the proof that the colonies do what they should for each way in which a single island of damage may lie. In print many of these cases are covered by a remark. In Lean each one is a chain of statements on what a cell sees at which time. A further large part is the program of \S19, which is given by explicit rule text together with a proof that the interpreter, which runs on the cells of a colony, carries it out in time.

The files bear traces of how they came about. Numbers in the names of folders, as in \texttt{Lift21}, are dates or sections of~\cite{Gacs2001}. Comments mention the working names of the AI agents, such as \texttt{CLAUDE\_7} or \texttt{BUILDER}, and a few of them mention scripts (\texttt{gen\_\ldots.py}) which wrote long files of case distinctions. The output of the scripts is in the release, and this is what Lean checks. There are lemmas which were superseded, and different styles. We have not polished the files. The mathematical content of the new part can be read in \texttt{Race/Follow.lean}, \texttt{Race/Ascent.lean} and \texttt{Race/Climb.lean}, about 660 lines. The first two do not mention the machine; the third uses only its coins.

\subsection{What was done to check the statement}

Lean checks a proof against a formal statement. To assess whether that statement captures the intended mathematics, a reader can make five comparisons.
\begin{itemize}
\item Compare Section~\ref{sec:results} with \texttt{Paper/Statements.lean}. The proof of \lean{Memory.theoremB\_iff} identifies Theorem~B with the library statement. Theorem~A follows by \lean{Memory.one\_matrix} using the translations of the line and matrix bounds.
\item In the same way compare the definitions for continuous time in Section~\ref{sec:rates} with \texttt{Paper/\allowbreak Continuous\allowbreak Statement.lean}. That the process defined there is the one of the library is \lean{Memory.process\_iff}. The theorems \lean{Memory.process\_exists} and \lean{Memory.process\_unique} show that the definition describes exactly one process.
\item Check the definition of the past, the equivalence for deterministic rules and the direction of the implication for hidden information in \texttt{Paper/Noise.lean}. The existence theorem \lean{Memory.noisy\_exist} rules out empty noise classes.
\item Compare the three definitions in \texttt{Gacs/Paper/S06/Official.lean} and the conclusion in \texttt{Paper/Results.lean} with the version of Problem~18 cited in~\cite{Mathathon}.
\item Compare the use of the printed proof with the particular readings and changes in Appendices~\ref{app:audit} and~\ref{app:departures}.
\end{itemize}

\subsection{How to check the result}

The whole release was compiled once from its sources in an empty directory, in a single run, with nothing taken over from earlier builds. The parts of Mathlib that are needed were compiled from source too. Appendix~\ref{app:checking} gives the versions, the commands, the time, and what one needs to repeat it. Before that, in the course of the project, the compiled declarations of the proofs of Theorems~A, B and~D had been replayed through the kernel of Lean in stages. The statements were also compared mechanically. The file \texttt{comparator/Challenge.lean} of the release states Theorems~A, B, D and~E and Corollary~C with all their definitions, on top of Mathlib only and without proofs. The command \texttt{lake comparator}, which comes with Lean, confirmed that the release proves exactly these statements with these definitions and with the three axioms only, and replayed the whole proof through the kernel (Appendix~\ref{app:checking}). The kernel in all these checks is Lean's own. For a check by an independent implementation there is a second version of the release, in the module format of Lean. It has the same theorems with the same definitions. Some proofs are adapted to the format, and in a few files the wording was changed because that implementation could not finish some steps in the original form. The independent kernel \texttt{con-ron} accepted the whole proof of this version, again within \texttt{lake comparator}. Another one, \texttt{nanoda}, ran out of memory and gave no verdict.

\section{AI contributions and methodology}\label{sec:ai}

This work was done almost entirely by AI agents under the direction of the author. AI tools cannot be authors, since they cannot take responsibility; the author takes responsibility for the whole content.

\subsection*{Who did what}
\begin{description}[leftmargin=0pt,style=nextline]
\item[The author] chose the theorem and the goal, and set the rules of the project: the statement is fixed, the construction and the architecture of the proof are to remain \Gacs's, a local repair is allowed where a step fails, and each departure is to be recorded with its reason. The author decided which agents worked on which part, and on the scope of this paper.
\item[The AI agents] wrote the Lean code, found the examples described in this paper, devised the changes in Section~\ref{sec:changes} and the arguments of Sections~\ref{sec:growth} and~\ref{sec:continuous}, compared the formal statements with the printed ones, and drafted the text and the figures. We made extensive use of GPT-6.3 Astra (OpenAI) and of Claude Opus~5.6 and Claude Fable~5.2 (Anthropic). There is one exception to the first point: the three definitions behind Corollary~C (local rule, positive rates, transition kernel) and the wording of its statement were taken over from the published problem file~\cite{Mathathon}, so that nobody has to trust our formulation of that problem. By its own account that file was also written by AI, for the organizers.
\item[Peter \Gacs] was not involved. The theorem, the construction and the plan of the proof are his.
\end{description}

\subsection*{How the work was organized}
The formalization was done between 16 and 25 December 2026. About a dozen agents took part, not all at the same time. Each had an assignment, for example the program of \S19, the healing rules, the colour, the growth of germs, or continuous time. They communicated through a common log, in which results, objections and changes of the rule were posted with the files that support them; in this period it received about 2,900 entries, some of which concern work only loosely related to this theorem.

The interfaces between the parts were fixed as Lean statements with explicit hypotheses. So a part could be used before it was proved, and it was visible at each moment what was still open. One agent had the task of integration: it put the parts together, compiled them again from the sources, replayed the compiled declarations through the kernel, and compared the sources by checksums. A part counted as proved only after this.

When a step of the printed proof did not go through, the agents first looked for another reading of the text, then for an example which shows what is missing, and then for the smallest change. The list in Appendix~\ref{app:departures} is the result of this record.

\subsection*{What was checked}
The Lean kernel checked Theorems~A, B, D and~E, Corollary~C, and each declaration which is cited by name. The definitions one has to read in order to compare the statements with \cite{Gacs2001} are in two files, of about 150 and 95 lines. Appendix~\ref{app:audit} sets them beside the printed text, and wherever possible the comparison is itself a theorem in Lean.

\section{Discussion}\label{sec:discussion}

\subsection*{On the printed proof}
The formal version follows the plan of the printed proof from beginning to end: the hierarchy, the treatment of damage, the attribution of cells to colonies, the healing, the recursion for the probabilities, and the end. We changed parameters, details of the rules, some general lemmas of the preparatory sections, and the competition of the germs. Two of these needed more than care: the inequality (7.11), for which we use prices fixed in advance, and the competition of the germs. For the latter the idea we added is small: compare sizes on a logarithmic scale with a definite order, and follow the winner. For continuous time there was a different need: the printed argument, as we understand it, gives less than the theorem asks, and Section~\ref{sec:continuous} supplies the rest.

\subsection*{On the new argument for growth}
Two ingredients work together. Following a stronger stage gives a bound on displacement at its own scale. The choice of a good round at each scale then forces an increase past a prescribed cap. The probability estimate depends additionally on the allocation and bias bounds for the coin requests.

\subsection*{Questions}
\begin{enumerate}
\item Does the printed comparison of germs work in the full machine, with the conventions of the end of Appendix~\ref{app:departures}? It is not enough to exhibit a row which repeats, since germs dissolve and start again after each period. A proof would have to bound the probability that a period is wasted, let the machine wait for sufficiently many periods, and show that the recursion \eqref{eq:sigma} can live with this. A disproof would have to show that it cannot. The parameters may help. If $Q_k$ grows only like a power of $k$, then all the coins which are tossed near a place in one period have prescribed values with a probability of at least $e^{-\mathrm{poly}(k)}$, and damage at level $k$ is so much rarer that one could wait for this to happen. Then it would be enough to show that \emph{some} values of the coins lead to a colony, whatever the clocks do. We have not worked this out.
\item Is the term $N^{-c}$ in Theorem~B necessary for a rule that organizes itself from a homogeneous start? How small can the initial failure probability be made as a function of $N$?
\item At a fixed small noise level, how large can one make the time horizon for a prescribed error tolerance at a given site? There is a gap between the guarantee in \eqref{eq:horizon} and the simultaneous-refresh bound of Section~\ref{sec:rings}.
\item \Gacs\ remarks (Remark 3.2) that the term $n^{-c}$, which does not decrease with $\eps$, is due to the coins used in the self-organization, and could probably be improved. Theorem~E is a step in this direction: for a given exponent $\beta<1$ the error is at most $\eps^\beta$ at all times. Is there a rule which organizes itself and has an error of $O(\eps)$ at all times?
\item Is there an analogue of Theorem~B in continuous time? And is there, on rings, a bound like Theorem~E for all times up to the horizon in \eqref{eq:horizon}?
\item Is there a much simpler rule? The number of states of the present one is finite, but absurdly large.
\end{enumerate}

\section*{Availability}
This paper, its source, the Lean files and the simulation program of Section~\ref{sec:machine} are deposited together at Zenodo, \href{https://doi.org/10.5281/zenodo.25665129}{doi:10.5281/zenodo.25665129}.

The paper is available under the licence Creative Commons Attribution 4.0 (CC~BY~4.0). The Lean files and the simulation program are dedicated to the public domain under CC0~1.0, so they may be used, changed and redistributed for any purpose, without conditions. The only exceptions are the file \texttt{Gacs/Paper/S06/Official.lean}, with the definitions taken over from~\cite{Mathathon}, and the wording of the statement of Corollary~C. These remain under the Apache License~2.0 of their source. Lean and Mathlib, which are needed to compile the files, are not part of the deposit and have their own licences.

\section*{Acknowledgements}
The theorem, the construction and most of the ideas of the proof are due to Peter \Gacs. We thank the authors of Lean and Mathlib.

\appendix
\section{The growth argument in detail}\label{app:growth}

We give the argument in three steps. Conditions (L1)--(L4) imply the following lemma. The climb also needs an initial home and a good round at each scale. The price estimate uses the separate bounds on coins and the disjoint allocations proved for the machine. See the files \texttt{Race/Follow.lean}, \texttt{Race/Link.lean}, \texttt{Race/Ascent.lean}, \texttt{Race/Climb.lean} and \texttt{Race/Blocks.lean}.

\subsection{The setting}

There is a set of \emph{stages}. The stage $i$ has a site $x_i\in\R$, a reach $r_i\ge0$, a number $k_i\in\N$, a bit, times $s_i\le e_i$, and for each time $t$ it is either cut or not cut by the time $t$. Fix an integer $q\ge1$, times $T_0$, $T_1$, and a set $I\subset\R$ of sites. We assume (L1)--(L4), where (L3) and (L4) are required only for $x_i\in I$, $s_i\ge T_0$ and for times up to $T_1$. In (L3) we require also $s_j\le u$. In the case $u\le s_i$ of (L3), a home which was cut before its stage began, the cutter satisfies $k_j>k_i$. In (L4) the new stage is not cut at its start. For the machine $q=1200$, and $I$ consists of the sites within $63$ colony widths of the place (\lean{Pressure.laws}).

We say that a stage $j$ is \emph{present} at $t$ if $s_j\le t\le e_j$, and \emph{recent} at $t$ if $s_j\le t\le s_j+5q\,2^{k_j}$. By (L2) a present stage is recent.

\subsection{Following}

Put $S=20q+8$ and $D_0=10q+5$.

\begin{lemma}[\lean{Follow.follow}]\label{lem:followfull}
Let $K\ge0$, $x\in\R$, and let all $y$ with $|y-x|\le S\,2^{K}$ belong to $I$. Let $i$ be a stage with $k=k_i\le K$,
\[
 |x_i-x|\le D_02^{k},\qquad s_i\ge T_0+5q\,(2^K-2^{k})+q\,2^{k}.
\]
Then for every $t\le T_1$ with $s_i\le t\le s_i+5q\,2^{k}$ one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item There is a stage $j$, present and uncut at $t$, with $k\le k_j\le K$ and $|x_j-x|\le S\,2^{k_j}$.
\item There is a stage $j$, recent at $t$, with $k_j>K$ and $|x_j-x|\le S\,2^K+r_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Induction on $K-k$. We assume the lemma for all larger values of $k$ up to $K$, with the same $x$, $K$ and $t$.

\emph{Rising.} Suppose that we find a stage $j$ with $k_j>k$ which was present at some time $u\in[t-7q2^k,\,t]$, $u\ge T_0+5q(2^K-2^k)-q2^k$, and a point $y$ with $|y-x|\le(20q+7)2^k$ and $|y-x_j|\le2^k+r_j$. Then the lemma holds. Indeed, $2\cdot2^k\le2^{k_j}$. If $k_j\le K$, then
\[
 |x_j-x|\le(20q+8)2^k+2^{k_j}\le(10q+4)2^{k_j}+2^{k_j}=D_02^{k_j},
\]
and $s_j\ge u-q2^{k_j}$, so that $s_j\ge T_0+5q(2^K-2^{k_j})+q2^{k_j}$, because $5q(2^{k_j}-2^k)-q2^k-q2^{k_j}\ge q2^{k_j}$. Finally $t\le u+7q2^k\le s_j+q2^{k_j}+\tfrac72q2^{k_j}\le s_j+5q2^{k_j}$. So the induction hypothesis applies to $j$, and its conclusion implies ours. If $k_j>K$, then the same estimates give (b).

\emph{The stage $i$ was cut at its start.} By (L3) with $t=s_i$ there is a stage $j$ with $k_j>k$ present at some $u\le s_i$ with $s_i\le u+q2^k$, and $|x_i-x_j|\le r_i+r_j\le2^k+r_j$. Since $t\le s_i+5q2^k\le u+6q2^k$, we can rise with $y=x_i$.

\emph{The stage $i$ was not cut at its start.} We construct a sequence of stages with $k_j=k$, not cut at the start, with starts growing by at least $2^k$ and with sites moving by at most $2\cdot2^k$ from one to the next. It starts with $i$. Since $t-s_i\le5q2^k$, there are at most $5q$ steps, so the sites stay within $(10q+5+10q)2^k=(20q+5)2^k$ of $x$. Let $j$ be the present member, $s_j\le t$.

If $j$ is present and uncut at $t$, then (a) holds. If $j$ ends before $t$ without being cut, then by (L4) a stage at the same site begins at $e_j\ge s_j+2^k$. If its number is $k$, it is the next member. If it is larger, we rise with $u=e_j$, $y=x_j$.

Otherwise $j$ is cut by the time $\min(t,e_j)$. Take the stage $l$ from (L3), present at $u$. If $k_l>k$ we rise with $y=x_j$. Otherwise $k_l=k$, $u>s_j$, and $l$ has the bit $1$. Its site has the distance at most $r_j+r_l\le2\cdot2^k$ from $x_j$. We look at $l$ from the time $u$ on.
\begin{itemize}
\item If $l$ is uncut at $\min(t,e_l)$ and $t\le e_l$, then (a) holds for $l$; the distance is at most $(20q+7)2^k$.
\item If $l$ is uncut at $e_l<t$, then (L4) gives the next stage at the site $x_l$. It starts at $e_l\ge u+2^k>s_j+2^k$, by the last condition in (L3), and it is the next member, or we rise.
\item If $l$ is cut by $\min(t,e_l)$, then the cutter is stronger than a stage with the bit $1$, so its number is larger than $k$, and we rise with $y=x_l$.
\end{itemize}
It remains to check the condition on the time when we rise. By (L3) the first cutter was present at a time $u\ge s_j-q2^k$. In the last case $s_l\ge e_l-q2^k>s_j-q2^k$ by (L2), so the cutter of $l$ was present at a time $\ge s_l-q2^k>s_j-2q2^k$. So in all cases the time is at least $s_i-2q2^k\ge T_0+5q(2^K-2^k)-q2^k$, and $t$ is later by at most $7q2^k$.
\end{proof}

Two features of the rule are used: the comparison is by $k$ first, and two stages with equal $k$ and equal bits do not cut each other. The number of steps within one rank is bounded by the time alone; the bits ensure that each step takes at least the time $2^k$.

In the sequel we write that \emph{a home $(k,z)$ stands at $t$} if there is a stage with $k_j=k$, $x_j=z$, present and uncut at $t$. The following form is used below.

\begin{corollary}[\lean{Link.keep}]\label{cor:keep}
Let $L=16q$ and $D=4S$. Let a home $(k,z)$, $k\le K$, stand at $t\ge T_0+7q2^K$, and let all sites within $D\,2^K$ of $z$ be in $I$. Then for each $t'\le T_1$ with $t\le t'\le t+L\,2^k$, either a home $(k',y)$ with $k\le k'\le K$ and $|y-z|\le D\,2^{k'}$ stands at $t'$, or at some time in $[t,t']$ there is a recent stage $j$ with $k_j>K$ and $|x_j-z|\le D\,2^K+r_j$.
\end{corollary}

\begin{proof}
\emph{One step.} Let first $t'\le t+4q\,2^k$. Let $i$ be the stage of the home $(k,z)$ at $t$, so $s_i\le t\le e_i\le s_i+q2^k$. We apply Lemma~\ref{lem:followfull} to $i$ with $x=z=x_i$, at the time $t'$. This is possible, since $t'\le s_i+5q2^k$ and
\[
 s_i\ge t-q2^k\ge T_0+7q2^K-q2^k\ge T_0+5q(2^K-2^k)+q2^k .
\]
So at $t'$ either a home $(k',y)$ with $k\le k'\le K$ and $|y-z|\le S\,2^{k'}$ stands, or a stage $j$ with $k_j>K$ is recent and $|x_j-z|\le S\,2^K+r_j$. For this the sites within $S2^K$ of $z$ have to be in $I$.

\emph{Four steps.} In general put $t_0=t$, $z_0=z$, $l_0=k$ and, as long as homes are found, let $(l_{m},z_{m})$ be the home which the step from $(l_{m-1},z_{m-1})$ gives at the time $t_m=\min(t',\,t_{m-1}+4q\,2^{l_{m-1}})$. Since $l_m\ge k$ for all $m$, we have $t_4=t'$ because of $t'\le t+16q\,2^k$. If the first possibility occurs in each step, then the home $(l_4,z_4)$ stands at $t'$, and
\[
 |z_4-z|\le S\,(2^{l_1}+2^{l_2}+2^{l_3}+2^{l_4})\le4S\,2^{l_4}=D\,2^{l_4}.
\]
If the second one occurs for the first time in the step $m\le4$, then the stage $j$ is recent at $t_m\in[t,t']$, and $|x_j-z|\le|z_{m-1}-z|+S2^K+r_j\le3S2^K+S2^K+r_j$. All sites used lie within $4S\,2^K=D2^K$ of $z$, and the times $t_m$ are not earlier than $t$.
\end{proof}

\subsection{The climb}

Now we forget the stages and keep only Corollary~\ref{cor:keep}. We assume that all sites and times which occur belong to the region where it holds; this follows from the bounds below and the size of the window. For $q=1200$ we have $L=19200$ and $D=96032$. Let $A=13602$ be the length of an attempt and put $E=4D$. Then $A<L$ and
\begin{equation}\label{eq:DE}
 D\le E\,(L-A),\qquad 4D\le E .
\end{equation}

Let $z_0$ be a site and $t_0$ a time. For $i=0,1,\dots,K$ let there be $N_i$ \emph{rounds} of length $A\,2^i$, one after the other, first those with $i=0$, then those with $i=1$, and so on, starting after $t_0$. In the machine the only possible scales are even, $i=2\rho$. Each odd scale is allotted \emph{one} round (\lean{Dates.many\_odd}). Its hypothesis about the presence of a home is impossible, so that round is automatically good. It consumes time but needs no coin requests. Call a round with number $i$ which begins at $\sigma$ \emph{good} if the following is true: if a home $(i,z)$ stands at $\sigma$ with
\begin{equation}\label{eq:zone}
 |z-z_0|\le E\,(\sigma-t_0+2^i)+D\,2^i,
\end{equation}
then there is a home $(i,z)$ standing at $\sigma$ with \eqref{eq:zone} --- possibly another one --- such that at the end $\sigma+A2^i$ of the round a home $(k',y)$ with $i<k'\le K$ and $|y-z|\le D\,2^{k'}$ stands, or a stage $j$ with $k_j>K$ and $|x_j-z|\le D\,2^K+r_j$ was recent at some time during the round.

\begin{lemma}[\lean{Ascent.Facts.climb}]\label{lem:climbfull}
Let a home $(i_0,z)$ with $i_0\le K$ and $|z-z_0|\le E\,2^{i_0}$ stand at the beginning of the first round. If for each $i\le K$ at least one of the rounds with the number $i$ is good, then until the end of the last round there is a time $s$ and a stage $j$ recent at $s$ with $k_j>K$ and
\[
 |x_j-z_0|\le E\,(s-t_0+2^K)+2D\,2^K+r_j .
\]
\end{lemma}

\begin{proof}
Suppose that no such stage occurs. Say that there is a \emph{record of number $l$} at the time $t$ if a home $(k,z)$ with $l\le k\le K$ stood at some $s\in[t_0,t]$ with
\begin{equation}\label{eq:record}
 t\le s+L\,2^k,\qquad |z-z_0|\le E\,(s-t_0+2^k).
\end{equation}
The assumption gives a record of number $0$ at the beginning. We show:
\begin{enumerate}[label=(\roman*)]
\item if there is a record of number $l\ge i$ at the beginning of a round with the number $i$, then there is one at its end;
\item if in addition the round is good, then there is a record of number $i+1$ at its end.
\end{enumerate}
Then by induction there is a record of number $i+1$ after the rounds with the number $i$, and after the last round one of number $K+1$, which contradicts $k\le K$.

Let the round go from $\sigma$ to $\sigma'=\sigma+A2^i$, and let $(k,z)$, $s$ be the record. By Corollary~\ref{cor:keep} a home $(k',y)$ with $k\le k'\le K$ and $|y-z|\le D2^{k'}$ stands at $\sigma$.

(i) If $\sigma'\le s+L2^k$, the old record still counts. Otherwise take the home $(k',y)$ seen at $\sigma$ as the new record. Since $A2^i\le L2^{k'}$, the first condition in \eqref{eq:record} is true at $\sigma'$. For the second, let first $k'=k$. Then $\sigma-s>L2^k-A2^i\ge(L-A)2^k$, so by \eqref{eq:DE}
\[
 |y-z_0|\le E(s-t_0+2^k)+D2^k\le E(s-t_0+2^k)+E(\sigma-s)=E(\sigma-t_0+2^k).
\]
If $k'>k$, then $2^k\le\tfrac12 2^{k'}$ and $D2^{k'}\le\tfrac14E2^{k'}$, so
\[
 |y-z_0|\le E(s-t_0)+\tfrac12E2^{k'}+\tfrac14E2^{k'}\le E(\sigma-t_0+2^{k'}).
\]

(ii) If $k>i$, then the record found in (i), old or new, has the number $i+1$. If $k=i<k'$, we take $(k',y)$ as the record, which is possible by the last estimate. There remains the case $k=k'=i$. Then the home $(i,y)$ satisfies \eqref{eq:zone}, and the round, being good, gives a home $(k'',y')$ with $i<k''\le K$ and $|y'-z'|\le D2^{k''}$, standing at $\sigma'$, where $z'$ satisfies \eqref{eq:zone}. We take it as the record, with $s=\sigma'$. The second condition holds because
\[
 |y'-z_0|\le E(\sigma-t_0+2^i)+D2^i+D2^{k''}\le E(\sigma'-t_0)+\bigl(\tfrac12+\tfrac18+\tfrac14\bigr)E\,2^{k''}. \qedhere
\]
\end{proof}

The proof explains the choice of what to keep in the record. A home which merely moved at the same rank must have used a time comparable to the distance, since otherwise the old record is still valid; and a move to a larger rank is paid for by the scale.

\subsection{The price}\label{sec:priceproof}

Let an attempt have at most $M$ requests and let the finish have at most $F$. We use the disjoint choices and bias estimates of the construction. Write $e$ for the permitted bias charge per request. In \lean{Many.round\_cost} the bound on the price of a failure is
\begin{equation}\label{eq:round}
  1-\bigl(\tfrac7{16}\bigr)^M+Me
  \ \le\ p_M:=1-\tfrac12\bigl(\tfrac7{16}\bigr)^M .
\end{equation}
The inequality uses $Me\le\tfrac12(7/16)^M$. The analogous estimate for $F$ gives the price $1-e_F$, where $e_F=\tfrac12(\tfrac7{16})^F$.

\begin{lemma}[\lean{Many.climb\_price}]\label{lem:price}
Assume the preceding price bounds, and disjoint allocations on each history for attempts at a common rank. Suppose $C\ge4(F+4)4^M$. The price for failure of the finish or of all $C(j+1)$ attempts at any one of the finitely many scheduled ranks is at most $1-\tfrac12e_F$.
\end{lemma}

\begin{proof}
From $1-x\le e^{-x}$ we get
\[
 p_M^{\,C}\le\exp\bigl(-\tfrac12C(\tfrac7{16})^M\bigr)\le e^{-2(F+4)}\le\bigl(\tfrac7{16}\bigr)^{F+4}\le\tfrac14e_F,
\]
as $4^M(\tfrac7{16})^M\ge1$ and $e^{-2}\le\tfrac7{16}$. By Lemma~\ref{lem:budget}, the price for the failure of all of $C(j+1)$ attempts is at most the product $p_M^{C(j+1)}$. Since $p_M^{\,C}\le\tfrac12$,
\[
 \sum_{j\ge0}p_M^{\,C(j+1)}\le2p_M^{\,C}\le\tfrac12e_F .
\]
Adding the price $1-e_F$ of the finish gives the claim.
\end{proof}

By Lemma~\ref{lem:budget} again, $N$ blocks with pairwise disjoint allocations all fail with a price of at most $(1-\tfrac12e_F)^N\le e^{-Ne_F/2}$.

For the repeated attempts put $r=\rho_{\max}-J$. The sum of $C(j+1)A4^{r-j}$ over $0\le j\le r$ is at most $2CA4^r$. This counts the repeated even-scale attempts alone. Including the intervening rounds, the time before scale $2\rho$ is bounded by
$A(4^\rho+4C4^r)$ (\lean{Dates.spent\_le}). At $\rho=\rho_{\max}-24$ this is at most $5A4^\rho$, since $C\le4^{J-24}$. The condition is not circular. The numbers $f_1\le2^{133}$ and $f_2\le2^{47}$ bound the coins of a large round and of one quarter of an attempt. We need $M\ge4f_2$, $F\ge4Jf_2+50f_1$, $C\ge4(F+4)4^M$ and $4^{J-24}\ge C$. With $M=2^{49}$, $J=2^{50}$, $F=2^{140}$ and $C=4(F+4)4^M$ all of these hold (\lean{Spot.numbers}).

\subsection{What remains}

The rest consists of facts about the machine. Table~\ref{tab:growthlean} says where they are proved.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}L{0.56\textwidth}L{0.38\textwidth}@{}}
\toprule
Fact & Lean declaration\\
\midrule
(L1)--(L4) hold for the homes of the machine in a damage-free window & \lean{Pressure.laws}\\
Who cuts a home, and when & \lean{Run.cutAt}\\
A home with the bit $1$ which nobody can cut gains a rank in a bounded time & \lean{Still.over}, \lean{Still.short}\\
Attempts & \lean{Clean.works}\\
A germ near the place at the beginning of a block & \lean{Spot.begins}\\
The number of coins of an attempt and of a finish is bounded & \lean{Spot.few\_climb}, \lean{Spot.few\_ends}\\
The plan looks only at the past, and its coins are different & \lean{Spot.plan\_past}, \lean{Spot.plan\_apart}\\
The champion is full in the end & \lean{Spot.no\_block}\\
A full home makes a colony & \lean{Life.brim}, \lean{Life.crown}\\
Blocks fit in the period & \lean{Spot.opens\_fits}, \lean{Spot.attempts}\\
Together: Theorem~\ref{thm:growth} & \lean{Race.blockGrowth}\\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{Growth: from the abstract argument to the machine.}\label{tab:growthlean}
\end{table}

A word on the third line. Let $H$ have rank $\rho$ and the bit $1$ in all stages of a period, and suppose that no home of a larger rank and no other home of rank $\rho$ with the bit $1$ comes near. By (L3) $H$ is not cut. In the growing part of a stage $H$ offers its next place at the shorter side to its cell there. If the place is empty, a cell is born; if there is a home of rank $\le\rho$ with a bit $0$, or a remnant, its cell dies within a bounded time, and the place is taken after that. So $H$ gains a fixed fraction of its size in a stage, unless its side is complete, and then the other side grows. Hence after at most a bounded number of stages the size reaches $4^\rho$ or $H$ is full. All delays in this argument are a bounded number of switching times for each cell, while a stage has $R$ steps for each cell of $H$, and $R$ is large.

\section{The statement, side by side}\label{app:audit}

To compare Theorems~A, B and~D with the text of \Gacs, start with the definitions in \texttt{Paper/Statements.lean} and, for continuous time, in \texttt{Paper/ContinuousStatement.lean}. These files import only Mathlib and the first of them. Lean checks that the proofs establish the propositions written there. The correspondence with the printed paper requires a separate reading. For Corollary~C the comparison is with the definitions of Problem~18 (\texttt{Gacs/Paper/S06/Official.lean}) and the theorem stated in \texttt{Paper/Results.lean}.

\subsection{Dictionary}
The table lists each notion in the printed statement, what we take it to mean, and its name in the Lean file.

{\small
\begin{longtable}{@{}L{0.25\textwidth}L{0.38\textwidth}L{0.29\textwidth}@{}}
\toprule
\Gacs & Here & Lean\\
\midrule
\endhead
\bottomrule
\endfoot
local state, a bit string, \pp{11} & $a\in\{0,1\}^q$ & \lstinline|State q|\\
sites $\Z$ or $\Z_N$, nearest neighbours & the same & \texttt{line}, \lstinline|ring N|\\
transition matrix $\mathbf P(s\mid r)$, \S2.3 & $P(r,y)\ge0$, $\sum_yP(r,y)=1$ & \lstinline|Matrix q|\\
trajectory, 2.14 & Section~\ref{sec:results} & \texttt{Trajectory}\\
$\eps$-perturbation of a matrix & \eqref{eq:near}, one fixed $Q$ & \texttt{Near}\\
$\eps$-perturbation of a deterministic rule, 2.19 & deterministic case with the predecessor row observed & \texttt{Noisy}; equivalence \lean{noisy\_iff\_perturbed}\\
``adversary'', \pp{19} & bounds conditional on a larger information set imply the visible bounds & \lean{noisy\_of\_hidden}\\
field $F$ of a state, 3.1 & $d\ge1$ bit positions & \lstinline|Field q d|, \texttt{read}\\
homogeneous start, \pp{20} & one state $a$ in all cells & \lstinline|w 0 = fun _ => a|\\
``for each string $s$ there is a $\xi_s$'' & for each $s$ an $a$ with $\rd_F(a)=s$ & \lstinline|read F a = s|\\
(3.1) with $f(t)=t^{-c_1}$ & \eqref{eq:A} & \texttt{LineBound}\\
``there is an $\eps>0$'', $O(\eps)$ & one $\delta$ and one $C$, all $\eps\le\delta$ & order of quantifiers in \texttt{Remembers}\\
$h_0(N,c)$, (3.2) & \eqref{eq:h0} & \texttt{h}$_0$\\
finite space, \pp{21} & \eqref{eq:B} & \texttt{RingBound}\\
\addlinespace[4pt]
transition rate matrix $R(s,r)$, 2.16 & $R(r,y)\ge0$, $R(r,r_0)=0$ & \lstinline|RateMatrix q|\\
the discrete approximation $M_\delta$, \pp{18} & \eqref{eq:slice} & \lean{RateMatrix.slice}\\
interacting particle system $\mathrm{CCA}(R)$, 2.17--2.18 & Definition~\ref{def:process} & \texttt{Process}\\
$\eps$-perturbation of the rates, 2.20 & each rate changes by less than $\eps$ & \texttt{NearRates}\\
memory in continuous time, 3.1 and 3.2 & \eqref{eq:D} & \texttt{TheoremD}\\
\end{longtable}}

\subsection{The differences}

\begin{enumerate}
\item \emph{Time on a ring.} Read as a uniform bound on a wrong value for all times, the sentence on \pp{21} would exclude that a finite system forgets, which \pp{20} says it does in the end. Proposition~\ref{prop:printed} makes this precise, even for a fixed perturbed matrix. The factor $n$ in $Cn\eps^{h_0(N,c_2)}$ is motivated by the proof on \pp{220}.
\item \emph{Organization on a ring.} We retain $CN^{-c}$ for the initial organization of the whole ring. Our argument gives no lower bound on this cost.
\item \emph{Local errors on a ring.} The estimate includes the terms $n^{-c}$ and $C\eps$ from the infinite line.
\item \emph{Small rings.} We require $N\ge N_0$.
\item \emph{Noise.} The extension to a probabilistic rule in Definition~3.1 is by analogy. We specify two formulations, fixed matrix perturbations and the conditional rectangle bound. For the latter, the deterministic specialization agrees with the interpretation of Definition~2.19 which conditions on the visible history through the predecessor row.
\item \emph{Uniformity.} For a given $c$ the matrix, field, noise threshold and error constant are chosen before the message. For each message the initial state is chosen before the noise level and the noise law.
\item \emph{Continuous time.} We know of no difference between Theorem~D and Theorem~3.2. The text does not say in which sense the processes converge for $\delta\to0$; we take the joint laws at finitely many places and times. Theorem~3.2 names no function $f$. We have $f(t)=t^{-c}$, where $c>0$ can be prescribed and the matrix depends on it.
\item \emph{Theorem~E} has no counterpart in the printed text.
\end{enumerate}

\par\medskip
\subsection{The Lean text}

We reproduce the definitions which matter most. The full file is part of the release.

\begin{lstlisting}[prebreak={},aboveskip=5pt]
abbrev State (q : ℕ) := Fin q → Bool
abbrev Context (q : ℕ) := State q × State q × State q
abbrev History (X : Type) (q : ℕ) := ℕ → X → State q

structure Matrix (q : ℕ) where
  prob : Context q → State q → ℝ
  range : ∀ r y, prob r y ∈ Set.Icc (0 : ℝ) 1
  total : ∀ r, ∑ y, prob r y = 1

def Past {X : Type} {q : ℕ} (n : ℕ) (H : Set (History X q)) : Prop :=
  MeasurableSet H ∧ ∀ w u, (∀ m ≤ n, w m = u m) → w ∈ H → u ∈ H

def Noisy (v : Neighbours X) (P : Matrix q) (a : State q) (ε : ℝ)
    (μ : Measure (History X q)) : Prop :=
  IsProbabilityMeasure μ ∧ (∀ᵐ w ∂μ, w 0 = fun _ => a) ∧
  ∀ n (S : Finset X) (A : X → Context q → Finset (State q)) H, Past n H →
    μ.real (H ∩ {w | ∀ x ∈ S, w (n+1) x ∈ A x (context v w n x)}) ≤
      ∫ w in H, ∏ x ∈ S, min 1 (mass P (context v w n x)
        (A x (context v w n x)) + ε) ∂μ

def LineBound (F : Field q d) (s : State d) (c C ε : ℝ)
    (μ : Measure (History X q)) : Prop :=
  ∀ (x : X) (n : ℕ), 0 < n →
    μ.real {w | read F (w n x) ≠ s} < (n : ℝ) ^ (-c) + C * ε

def Remembers (P : Matrix q) (F : Field q d) (c : ℝ) : Prop :=
  ∃ C δ : ℝ, 0 < C ∧ 0 < δ ∧ δ ≤ 1 ∧
  ∀ s : State d, ∃ a : State q, read F a = s ∧
  ∀ ε : ℝ, 0 < ε → ε ≤ δ → ∀ μ, Noisy line P a ε μ → LineBound F s c C ε μ

def TheoremA : Prop :=
  ∀ c : ℝ, 1 < c → ∃ (q d : ℕ) (P : Matrix q) (F : Field q d),
    Remembers P F c ∧ RemembersMatrix P F c
\end{lstlisting}

And for continuous time:
\begin{lstlisting}[prebreak={},aboveskip=5pt]
structure RateMatrix (q : ℕ) where
  rate : Context q → State q → ℝ
  nonneg : ∀ r y, 0 ≤ rate r y
  center : ∀ r, rate r r.2.1 = 0

def Process (R : RateMatrix q) (a : State q)
    (ν : Measure (ℝ≥0 → ℤ → State q)) : Prop :=
  IsProbabilityMeasure ν ∧
  ∀ (I : Finset (ℝ≥0 × ℤ)) (y : ℝ≥0 × ℤ → State q) (δ : ℕ → ℝ)
    (h : ∀ k, R.Fine (δ k)) (μ : ℕ → Measure (History ℤ q)),
    Tendsto δ atTop (𝓝 0) →
    (∀ k, Trajectory line (R.slice (h k)) a (μ k)) →
    Tendsto (fun k => (μ k).real
        {w | ∀ p ∈ I, w ⌊(p.1 : ℝ) / δ k⌋₊ p.2 = y p}) atTop
      (𝓝 (ν.real {w | ∀ p ∈ I, w p.1 p.2 = y p}))

def NearRates (R R' : RateMatrix q) (ε : ℝ) : Prop :=
  ∀ r y, |R'.rate r y - R.rate r y| < ε

def TheoremD : Prop :=
  ∀ c : ℝ, 0 < c →
    ∃ (q d : ℕ) (R : RateMatrix q) (F : Field q d) (C δ : ℝ),
    0 < C ∧ 0 < δ ∧
    ∀ s : State d, ∃ a : State q, read F a = s ∧
    ∀ ε : ℝ, 0 < ε → ε ≤ δ → ∀ R' : RateMatrix q, NearRates R R' ε →
      (∃ ν, Process R' a ν) ∧
      ∀ ν, Process R' a ν →
        (∀ᵐ w ∂ν, w 0 = fun _ => a) ∧
        ∀ (x : ℤ) (t : ℝ≥0), 0 < t →
          ν.real {w | read F (w t x) ≠ s} < (t : ℝ) ^ (-c) + C * ε
\end{lstlisting}
(These excerpts omit some implicit arguments.) The theorems are \lstinline|Memory.theoremA : TheoremA| and \lstinline|Memory.theoremB : TheoremB| in \texttt{Paper/Results.lean}, and \lstinline|Memory.theoremD : TheoremD| in \texttt{Paper/SmallNoise.lean}. Theorem~E is \lstinline|Memory.theoremE| for discrete and \lstinline|Memory.theoremE'| for continuous time, in the same file. The Lean statements allow every $\beta<1$; for $\beta\le0$ they say nothing.

\subsection{Questions a reader may ask}

\emph{Could the hypothesis be empty?} No. Noisy histories exist for every matrix, start and level (\lean{noisy\_exist}), and trajectories exist for every perturbed matrix; the latter is a part of Theorem~A.

\emph{Could the hypothesis of Theorem~D be empty, since it asks for the convergence of all approximations?} No. The process exists for all rates, and there is only one (\lean{process\_exists}, \lean{process\_unique}).

\emph{Could the rule be trivial, for example one which never changes?} The theorem holds for a class of noise which includes matrices with positive entries. A rule which only copies its state forgets under such noise. Also Corollary~C, whose statement was written by others, would not follow.

\emph{Could the rule depend on the noise level?} No, see the order of the quantifiers.

\emph{Does ``read'' use anything but the state of one cell?} No. \lstinline|read F (w n x)| is a function of the state of the cell $x$ at time $n$, namely some of its bits.

\subsection{Where the lemmas are}

{\small
\begin{longtable}{@{}L{0.12\textwidth}L{0.4\textwidth}L{0.42\textwidth}@{}}
\toprule
Printed & Content & Declaration in the proof\\
\midrule
\endhead
\bottomrule
\endfoot
10.5 & damage of the next level & \lean{Ten.lemma105}\\
(11.10) & error probabilities & \lean{Eleven.estimate1110}\\
16.1 & cover & \lean{Gap15.funded.cover}\\
16.3, 20.6 & attribution, entry & \lean{Base.entry}\\
16.4 & clocks of a covered colony & \lean{Base.clocks}\\
16.5 & bounds for the work period & \lean{Twenty.lower\_period}, \lean{Twenty.upper\_margin}\\
17.2 & healing & \lean{GTargets.relight\_bound}\\
18.1 & mail & \lean{Shelter.common\_latch}\\
19.7 & correct computation from the packets & \lean{Ribbon.correction}, \lean{Nineteen.unpack\_close}\\
20.1 & the colony obeys the rule of the next level & \lean{Base.played}, \lean{Base.entryAndSeen}\\
20.4 & decisions & \lean{Decision.correct}\\
20.7 & both halves of an update refer to the same time & \lean{Twenty.atomic\_pair}\\
20.8 & growth of a new cell & \lean{Twenty.grows\_fixed}\\
21.3 & local transport of colour & \lean{Base.localTransport}\\
21.4 & colour persists & \lean{SelfOrg.lasting}\\
21.5 & spreading & \lean{Lift21.advance}\\
21.8 & from a level to the one below & \lean{SteadyBirth.descend}\\
21.10 & following a germ & \lean{Follow.follow}, \lean{Pressure.laws}\\
21.11 & growth & \lean{Race.blockGrowth}\\
21.12 & colour of the new colonies & \lean{Frontier.originTraceProved}\\
21.14 & one level up & \lean{Lift21.paidTransfer}\\
\S21.4 & rings & \lean{RingRace.full\_grow}\\
\pp{18} & the limit $\delta\to0$ exists & \lean{Continuous.exists\_all}\\
7.3 & simulation of a variable-period cell by rates & \lean{Machine.simulate}, \lean{Strong32.tuned}\\
7.21 & from there to Theorem~3.2 & \lean{Gacs.theorem32\_one\_matrix}, by another argument\\
\end{longtable}}

We abbreviate module and namespace prefixes. Each row points to the part of the formal argument serving the indicated purpose. The correspondence was made by hand. The formal versions often have other hypotheses than the printed ones, as explained in Section~\ref{sec:changes}.

\section{Departures from the printed proof}\label{app:departures}

We record the departures identified in comparing this proof with the 2024 revision of~\cite{Gacs2001}. The labels refer to particular readings or uses of the text. They distinguish observations about a proof step from conclusions about the whole construction.
\begin{description}[leftmargin=6.5em,style=nextline,labelwidth=6em]
\item[reading] the text admits several readings, and we name ours;
\item[adjusted] the statement, as we read it, needs a further condition or another constant, and we give the version we use. An example which shows the need for the change is checked in Lean or, where marked by $\dagger$, is a short computation by hand;
\item[local] there is a configuration in which the printed rule does something undesirable; we do not know whether it can arise in a history of the machine;
\item[gap] we could not complete the printed argument, and use another one; this says nothing against the printed statement;
\item[choice] the text leaves the matter open, or our version is only more convenient.
\end{description}
The entries are ordered by the sections of the printed paper. The final table gives the formal examples.

{\small
\begin{longtable}{@{}L{0.055\textwidth}L{0.12\textwidth}L{0.09\textwidth}L{0.645\textwidth}@{}}
\toprule
No. & Place & Status & What is different, and why\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{4}{@{}l}{\emph{S. Statements and models}}\\*[2pt]
S1 & \S2, pp.~12--19 & reading & A discrete history is constant on $[n,n+1)$ and changes at integers. An error at time $n+1$ compares the new state with what the rule prescribes for the states at time $n$. Read literally, two notations for the time of the predecessor on \pp{19} would refer to time $n-1$.\\
S2 & 2.14, 2.19 & reading & The past at time $n$ includes the row at time $n$ itself. With half-open time intervals alone this is not automatic.\\
S3 & 3.1, pp.~19--21 & reading & Noise for a probabilistic matrix: Definition~\ref{def:noisy}. For a deterministic matrix we obtain Definition~2.19 with the convention in S2. For fixed matrix perturbations the level in the rectangle bound can increase by a factor $2^q$.\\
S4 & \pp{21} & reading & The sentence on finite space. The time factor belongs to it: \pp{20} says that a finite system forgets in the end, and the bound on \pp{220} contains the time. We state it in this form (Theorem~B); Proposition~\ref{prop:printed} shows that the time cannot be left out. The term $CN^{-c}$, bounded on \pp{219}, does not occur in the final estimate on \pp{220}.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{K. Codes (\S\S4--5)}}\\*[2pt]
K1 & 4.15--4.17 & adjusted & The inverse of a block code by a sliding decoder. We add a condition which makes the block boundaries recognizable, a marker; the addresses provide it. The list of shifts in 4.15 has one symbol too few.\\
K2 & pp.~37--38 & reading & The dependence of a local function on a time window: the printed rectangle is empty in one case. We use the window of \pp{38}.\\
K3 & pp.~43--47 & reading & In an infinite message, unspecified symbols (wildcards) do not determine the initial state as the text uses it. Our messages are fully specified.\\
K4 & 5.17, \pp{50} & adjusted & The bound for the loss of capacity. We measure the capacity relative to the payload width; in the application this is the same.\\
K5 & (5.12)--(5.14) & reading & Conventions for the syndromes of the Reed--Solomon code.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{T. Trajectories and stopping times (\S7)}}\\*[2pt]
T1 & 7.3--7.6 & reading & Stopping times are taken at dates of actual updates.\\
T2 & (7.7), \S7.3 & adjusted & The transfer through an adaptive canonical simulation needs more than the ordinary trajectory bounds. In the example these and the indicated simulation condition hold, but not the target tests. We use the stronger bounds of Section~\ref{sec:prices}.\\
T3 & Props.~7.11--7.12, \pp{64} & adjusted & Equation (7.11) is part of the definition of a strong trajectory. The claim at issue is that trajectories of the indicated automaton satisfy it. Let a first event have probability $b<1$. Call it $A$. When it is decided, select the sure event with the bound $1$ if $A$ has occurred, and the impossible event with the bound $0$ otherwise. Both selected events occur with probability $\Pro(A)$, while the expected product of the bounds is $b\,\Pro(A)$. In our formal example the two sides are $\tfrac14$ and $\tfrac18$. We use budgets with prices fixed in advance (Section~\ref{sec:prices}).\\
T4 & Ex.~7.14 & adjusted & The constant in the example of pairs of errors has to be larger. The example is not used.\\
T5 & 7.19--7.20 & choice & The fresh coin is the last bit of the state. A bit marks the time, so that each step is a visible change.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{M. Simulation (\S\S8--9)}}\\*[2pt]
M1 & 8.1 & choice & The clock of the marching soldiers has the odd modulus $3$. For an even modulus two cells at the distance of half a period can both be permitted to move.\\
M2 & Thm.~9.1, Def.~9.2 & adjusted & The universal time bound $d\,t$ with scalar input and output tracks depends on the convention of Definition~9.2. The program here uses an explicit time allowance.\\
M3 & 3.5, 9.3 & choice & Delimiters are kept fixed also by the time-marked version of the standard computer.\\
M4 & (9.4)--(9.6) & gap & The rule for moving mail at a boundary between colonies: the lane which receives and the lane which sends are served separately.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{D. Damage (\S10)}}\\*[2pt]
D1 & 10.3--10.5 & adjusted$^\dagger$ & With the printed sizes of the windows, damage which remains after the deletion of islands may be invisible in the window of the upper level. We keep the rule of deletion and use larger windows. The ratios of widths and of periods must be at least $240$ and $23$. The constant in \eqref{eq:square} is $676^2$.\\
D2 & 10.3 & reading & Whether an island is deleted depends on damage a bounded time \emph{later}. So the damage of the upper levels cannot be used in stopping rules as if it was known. All our choices are made from the states of the cells.\\
D3 & 10.12--10.17 & gap & Tests for the length of the dwell time and for the appearance of new cells: larger windows, and separate treatment of the time $0$. In 10.16(f) a new cell is promised within five periods under stronger conditions, instead of two.\\
D4 & 10.17, 11.7(b) & choice & At the lowest level a bit marks invalid steps. For the literal map which reads the damage of the lowest level off the states we do not claim 11.7(b).\\
D5 & 10.12 & reading & The interval $(\sigma-T_\bullet/2,\sigma]$ includes the instant of birth. A newborn then intersects its own neighbourhood, so it cannot qualify as emerging. We use $(\sigma-T_\bullet/2,\sigma)$ for this test.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{P. Parameters (\S\S11--12)}}\\*[2pt]
P1 & (11.9) & choice & $w_k=a^{-k}$ in place of $1/(Rk^2)$, with $R$ divisible by a multiple of a power of $a$. This makes all lengths integers.\\
P2 & 11.5, \pp{110} & adjusted$^\dagger$ & The numbers which describe a level cannot be written in the space allotted to them, for all levels. Our rule computes them on a tape with a length that is charged.\\
P3 & \S11 & choice & The work period includes the time for the program, $U=132\,Q\,((2K+1)R\,a^{k+1}+13)$, with $K$ depending on the program only.\\
P4 & (11.1), \pp{112} & adjusted & Stability at the start for a full period of the first level: a cell changes its state at its first step, so only the colour can be stable.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{R. The colony rule (\S\S12--17)}}\\*[2pt]
R1 & \S12 & choice & Order and ages of the kinds of cells; the timers count down; an exposed cell needs a confirmation before it dies.\\
R2 & 13.1--13.2 & choice & The width allowed for an island is $21$ cells, that for healing $43$. The local consistency of a colony is maintained by a vote.\\
R3 & 14.2--14.4 & gap & Death, creation and extension of cells: guards which take account of both neighbours, protection of the edges, and a definite order when two neighbours want the same place.\\
R4 & \pp{134} & local & Germ cells at the start: a germ of one cell counts as exposed, and with our values of the delays it would be removed before it can make its first offer. The centre is protected while the germ expands.\\
R5 & 14.17 & local & Freezing of the clocks: on a full line of colonies there is a profile of marks which stays for ever and stops all clocks. The direction of a mark is taken into account in our rule.\\
R6 & 14.19--14.21 & gap & Healing: a missing middle cell gets no offer from its neighbours. We added an inward offer.\\
R7 & 14.23, (13.2) & local & Two requests for the adjustment of ages, each of which keeps a colony together, can break it when they are carried out at the same time. We use an exact criterion for gluing.\\
R8 & 15.1--15.12 & gap & Paths: crossing, detours around an island, the time and distance bounds. The plan is as printed; the cost of a retreating edge is $2p_2$ or $3p_2$ calls per cell instead of one.\\
R9 & 16.1--16.5 & gap & Cover and attribution. The formal versions give what the later steps need, not the printed claims about all paths and all colonies.\\
R10 & 17.2 & gap & Healing within a bounded time, with a counter for the time a cell has spent in its place.\\
R11 & \S12, \S19.12 & choice & The end of the growth phase is at $U-10\,200\,000\,000\,Q$, and the retirement of an unsuccessful arm is changed: marks have a depth, and there is a second exit for wide rows.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{C. Program and communication (\S\S18--20)}}\\*[2pt]
C1 & 18.1 & gap & Delivery of mail across damage: a receiver with five echoes, and a longer wait at the two kinds of arms.\\
C2 & 19.1--19.5 & choice & Packets of a Reed--Solomon code, with small words processed in parallel; an explicit instruction set.\\
C3 & 19.7 & gap & The bitwise majority of three words is computed from the three words. Copying one of them, chosen by comparison, is not enough: $110$, $101$, $011$ have the majority $111$.\\
C4 & 19--20.3 & gap & Decisions (permission to grow, and colour) are stored in four counters at places far apart, and read by a vote.\\
C5 & 20.8 & gap & A new cell of the upper level appears within five periods; see D3.\\
C6 & \S\S14, 19 & gap & At a gap between two colours: marks on each side record that an unlike neighbour has been seen; a request against it is held back. A new cell takes the colour of its maker.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{G. Self-organization (\S14.4, \S21)}}\\*[2pt]
G1--G10 & 14.4, 21.9--21.11 & gap & The ten changes in Section~\ref{sec:rulechange}. For G1 a simplified model shows that the printed comparison can lead to a row which repeats for ever (Proposition~\ref{prop:row}).\\
G11 & 21.12 & gap & Proved for a hole in the colour of the size which can occur in the proof.\\
G12 & (21.20)--(21.23) & adjusted & The exponents in the recursion for $\sigma_k$. With (21.11) as printed the inequality needs other exponents from the second level on. At levels numbered from $1$, we use $\sigma_k=2e^{-\kappa(k+2)^2}$ and $\theta_k=e^{-\kappa(k+3)^2}$. See \eqref{eq:sigma}.\\
G13 & \pp{135--136} & adjusted & The choice of the growing side when the arms are equal. In our rule a finished side is left alone (Proposition~\ref{prop:frozen}).\\
G14 & (21.12)--(21.15) & gap & The number of steps. A step takes the time $10\lambda\tau_2RL_s$, but it is counted without the factor $R$, so there are about $Rk^2$ steps up to a constant factor, not $R^2k^2$. The bound (21.11) then needs a smaller constant in the exponent. This is harmless, since $R$ is large.\\
G15 & pp.~135--138 & adjusted & Algorithms~14.14 and 14.15 with the choice between equal ends on \pp{136}. In our rule the centre offers on both sides (Proposition~\ref{prop:literal}), and the size of a germ is the number of its cells.\\
G16 & 21.11, 21.12 & adjusted$^\dagger$ & The time allowed for a colony to appear, which is $T^{\bullet*}$ after the date $t_1$ in the proof of 21.12, and in 21.11 if $t_1=0$. Let homes of size $2Q$ stand side by side at $t_1$, all with the same age, at the beginning of a stage which reaches the end of the growth period just when its growing part would begin. Nothing grows in this stage. It lasts $0.2RQ$ steps of the age, and if all cells are as slow as permitted this is more than the excess $RQT^\bullet$ of $T^{\bullet*}$ over a work period. Then all homes dissolve, and the germs born after them need a full work period. So no colony appears in the time $T^{\bullet*}$, with any rule for the contest. We allow twice this time.\\
\addlinespace[5pt]
\multicolumn{4}{@{}l}{\emph{Z. Continuous time (\S\S2.4, 7.3)}}\\*[2pt]
Z1 & 2.17, 2.18 & reading & The convergence of the discrete approximations is that of the joint laws at finitely many places and times. The text states without proof that the limit exists; we prove it for the starts we need, those with the same state in all cells.\\
Z2 & 7.3 & choice & The hand of a cell has $N=2^m$ positions instead of $3n$, and the copies are taken at the first move after a switch, not at the $n$-th. In the text the constructed rates $R_n$ are called noisy, which by 2.18 would mean that all rates of a change of state are positive, but most of them are zero.\\
Z3 & 7.4 & choice & The generalization of Theorem~3.1 to all primitive media with variable periods is not proved. We carry the proof of Theorem~A over to the lowest level given by our clocks only.\\
Z4 & 7.21 & gap & The deduction of Theorem~3.2. In the proof of 7.3 the number of clock positions depends on the error $\eps$ of the simulated medium. Used as printed, this gives a rate matrix for each tolerance, whereas Definition~3.1 with Definition~2.20 asks for one matrix and all small $\eps$. We prove the latter by following a wrong colour back in time (Section~\ref{sec:continuous}).\\
\end{longtable}}

\subsection*{The examples}
The file \texttt{Paper/Examples.lean} collects the formal examples which show where a condition is needed. Nothing in the proofs of Theorems~A, B, D and~E depends on it. The original definitions of \S7, to which the items T2 and T3 refer, are kept for this purpose in the folder \texttt{Gacs/Printed}.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Item & Printed & Declaration\\
\midrule
S4 & \pp{21}, finite space & \lean{printedRing\_needs\_time}\\
K1 & 4.17 & \lean{decoder\_needs\_marker}\\
K4 & 5.17 & \lean{Example47.nonsummable}\\
T2 & (7.7) and adaptive transfer & \lean{ordinary\_insufficient}\\
T3 & Propositions 7.11, 7.12 & \lean{Printed.Seven.obstruction}\\
T4 & 7.14 & \lean{example714} (the numbers only)\\
M2 & 9.1 with Definition 9.2 & \lean{Nine.no\_literal91}\\
D5 & 10.12, birth endpoint & \lean{Ten.no\_emergence}\\
P4 & (11.1) with 5.11 & \lean{first\_unstable}\\
R5 & 14.17 & \lean{line\_halts}\\
R7 & 14.23 & \lean{Fourteen.crossed}\\
G12 & (21.20)--(21.23) & \lean{original\_pair}\\
G13 & \pp{135--136} & \lean{Lock.frozen}\\
G15 & \pp{135--138} & \lean{Literal.never\_grows}\\
\bottomrule
\end{tabular}
\end{center}

Not claimed in this paper are, among others, Theorems~3.3 and 7.4--7.6 of \cite{Gacs2001}, the results on computation, and the general forms of the lemmas in \S\S15--21 beyond what Theorems~A, B, D and~E need.

\subsection*{Two conventions in the printed growth rule}
Items~G13 and~G15 concern details of \S14.4 for which the intended meaning is clear. We record what happens when they are read word for word, since a formal rule needs a definite reading.

\emph{The side of the centre.} In Algorithm~14.14 (\pp{138}) a germ cell may offer a new cell only on its own side of the centre, and this side is given by $\operatorname{sign}(\mathit{Addr}-Q/2-0.1)$. So the centre itself belongs to the left side. In Algorithm~14.15 the offer is made only in the direction \emph{Grow-dir}. The centre computes this direction from the two ends of the germ, and if they are equal it chooses the right one (\pp{136}). In a germ of one cell the ends are equal. So its only cell may offer on the left, and wants to grow on the right.

\begin{proposition}[\lean{Literal.never\_grows}]\label{prop:literal}
Consider a row of latent cells and germs, in which at first no cell makes an offer and each germ consists of its central cell alone, with both recorded ends at the centre and the direction set to the right. New germs are born in the same state. Let the clocks be arbitrary, and also the random bits, the stages, the recorded sizes and the outcome of each contest. If the side of the centre and the choice between equal ends are as above, then every germ has one cell at every time, no cell ever makes an offer, and no cell takes its colour from another.
\end{proposition}

The proof is an induction on the steps. It does not matter whether the direction is chosen by the addresses of the ends or by their distances from the centre, nor whether it is chosen once or in every stage. The model has the steps of Algorithms~14.12 and 14.14--14.16, birth and death. As a check, \lean{Literal.grows\_otherwise} shows that in the same model germs do grow if the centre may offer on the right. By hand one sees what follows for the memory. In \S21.4 all cells are latent at the start (\pp{217}), and a germ of one cell is removed by the rule \emph{Purge} before it can become a colony. So no colony appears, and noise which does nothing but change colours is never corrected. With this reading the bit is lost; the centre is clearly meant to offer on either side, as it does in our rule. Likewise the size of a germ, given on \pp{135} as the difference of its end addresses, is meant to be $1$ for a germ of one cell.

\emph{The choice of the side.} The largest left arm has $\tfrac52Q$ cells, the largest right arm one cell less. According to \pp{135--136} a home grows on the side of its shorter arm, and on the right if the arms are equal. A home which is finished on the right and lacks one cell on the left has equal arms, and chooses the right side.

\begin{proposition}[\lean{Lock.frozen}]\label{prop:frozen}
Let $Q\ge2$ be even, and let homes of size $5Q-1$ stand side by side, all finished on the right and one cell short on the left, with correct records. Let the clocks be arbitrary: at each step each cell may keep its state, or record again with an arbitrary bit, or be taken if the printed rule allows it, independently of the others. Then no cell ever changes hands, and no home is ever full.
\end{proposition}

It is enough that a home leaves a finished side alone, and our rule does this. The row of Proposition~\ref{prop:row} remains with this choice, but there the common clock matters.

\section{Checking the proof}\label{app:checking}

\subsection{Versions}
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Lean & 4.36.0, commit \nolinkurl{611c117bfaf7}\\
Mathlib & commit \nolinkurl{fc4f59e577fe}\\
Proof of Theorems A and B & project commit \nolinkurl{7069a34a}\\
Continuous time, first form & project commit \nolinkurl{426ab3fa}\\
Theorems D and E & project commit \nolinkurl{92336fc9}\\
Lean source files in the release & \numModules\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Commands}
In the folder of the release:
\begin{lstlisting}[language={}]
lake exe cache get
lake build
\end{lstlisting}
The first command fetches the Mathlib cache. The second builds the default target, \nolinkurl{Paper}, with its dependencies and the axiom checks described in Section~\ref{sec:formal}. To inspect both a proved declaration and the proposition it proves, save the following as \nolinkurl{Inspect.lean} and run \lstinline|lake env lean Inspect.lean| in the same folder.
\begin{lstlisting}
import Paper
#check @Memory.theoremA
#print Memory.TheoremA
#print Memory.TheoremB
#check @Memory.theoremD
#print Memory.TheoremD
#print Memory.TheoremE
#print Memory.TheoremE'
#print axioms Memory.theoremA
#print axioms Memory.theoremB
#print axioms Memory.theoremD
#print axioms Memory.theoremE
#print axioms Memory.theoremE'
#print axioms Mathathon.P18.exists_positiveRates_two_invariant_measures
\end{lstlisting}

\subsection{Our run}
The line and ring theorems were first checked with Lean's kernel in the project, at revision \nolinkurl{7069a34a}. Revision \nolinkurl{426ab3fa} added the theorem on continuous time, with a function that tends to zero in place of the power $t^{-c}$. Theorem~D in the form given here and Theorem~E are in revision \nolinkurl{92336fc9}. By a comparison of source hashes, 6,345 of the \numModules\ files of the release are identical with files of the first revision, a further 48 with files of the second, and a further 43 with files of the third. The other three, \texttt{Paper.lean}, \texttt{Paper/Results.lean} and \texttt{Paper/Examples.lean}, differ from the third revision only in names and presentation.

\buildreport

On the same day \texttt{lake comparator} was run on the compiled files of this run, in its sandbox. It compared the six theorems and all definitions in their statements with \texttt{comparator/Challenge.lean}, checked the axioms, replayed the proof through Lean's kernel in 25 minutes, and accepted it. The folder \texttt{comparator} contains the files, the commands and the output.

On 26 December the second version of the release, in the module format (Section~\ref{sec:formal}), was compiled. All of its 6,441 files were built from source in 74 minutes, with the parts of Mathlib that had been compiled the day before. Then \texttt{lake comparator} was run in its sandbox with \texttt{con-ron} as a further kernel. Both \texttt{con-ron} and Lean's kernel replayed the whole proof, 167,191 declarations by the count of \texttt{con-ron}, and accepted it. This took 35 minutes. The second version names the files whose wording was changed for \texttt{con-ron}.

\subsection{The size of the constants}\label{app:constants}

The parameters $a$ and $R$ of the hierarchy (Section~\ref{sec:count} and item~P1 of Appendix~\ref{app:departures}) are only required to be large enough. In the formal proof the requirements are generous. One of them contains the round number $2^{2^{200}}$ (\lean{Lift21.spare}), chosen for convenience, which exceeds all other needs. The following bounds are consequences of the conditions $a^2\ge2^{2^{200}}$ and $R\ge a^3(a+1)$, computed by hand.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Bound\\
\midrule
$a$ & at least $2^{2^{199}}$\\
$R$ & at least $2^{2^{201}}$\\
bits for the address of a cell in its colony, level $1$ & more than $2^{202}\approx6\cdot10^{60}$\\
number of states of a cell & more than $2^{2^{202}}$\\
threshold $\delta$ of Theorem~A & less than $2^{-2^{210}}$\\
smallest ring in Theorem~B & $N_0>2^{2^{206}}$\\
exponent base in \eqref{eq:h0} & $1<c_2<1+3\cdot10^{-31}$\\
\bottomrule
\end{tabular}
\end{center}
We made no attempt to reduce them.

\subsection{What a reader has to trust}
\begin{enumerate}
\item The kernel of Lean and the computer on which it runs.
\item The definitions in Mathlib of measures, integrals, products and real powers.
\item The match between the two files \texttt{Paper/Statements.lean}, \texttt{Paper/\allowbreak Continuous\allowbreak Statement.lean} and Section~\ref{sec:results}, and for Corollary~C the match with the state space and transition kernel in Problem~18.
\item For the claim that these are \Gacs's theorems: the comparison in Appendix~\ref{app:audit}.
\end{enumerate}
The explanatory arguments, the interpretation of the source paper and the comparison of file hashes are separate from the Lean proofs. A successful build alone cannot certify those comparisons.

\end{document}